\pdfoutput=1
\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=465pt,textheight=664pt,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,amsmath,amsthm,microtype,booktabs,tikz}
\usetikzlibrary{arrows.meta,decorations.markings,calc}
\definecolor{deepblue}{RGB}{28,69,109}
\definecolor{vermilion}{RGB}{166,64,28}
\definecolor{pine}{RGB}{0,99,93}
\usepackage[colorlinks=true,linkcolor=deepblue,citecolor=pine,urlcolor=deepblue,
  pdfauthor={Mingchang Liu},pdftitle={Which three Dirichlet eigenvalues determine a triangle?}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\allowdisplaybreaks[1]
\begin{document}
\title[Which three eigenvalues determine a triangle?]{Which three Dirichlet eigenvalues determine a triangle?}
\author{Mingchang Liu}
\subjclass[2020]{Primary 35P05, 35R30; Secondary 35J05, 51M04}
\keywords{Inverse spectral problem, Dirichlet eigenvalues, triangles, shape derivatives}
\begin{abstract}
The first three Dirichlet eigenvalues determine a Euclidean triangle
up to congruence. For every other fixed triple of indices $i<j<k$,
we construct a real analytic family of scalene triangles with simple
first $k$ eigenvalues. Every neighborhood of one member contains two
nonsimilar members with equal eigenvalues at the three chosen indices.
The uniqueness proof combines a winding number argument with
computer-assisted bounds on a Jacobian. The counterexamples come from
eigenvalue crossings in isosceles triangles or from a one-dimensional
limit for thin triangles.
\end{abstract}
\maketitle

\section*{Introduction}
A triangle has three side lengths. Which three frequencies of a vibrating
triangular membrane with fixed edges suffice to recover them?
Write $\lambda_n(T)$ for the Dirichlet eigenvalues of $-\Delta$ on a
nondegenerate Euclidean triangle $T$, in nondecreasing order and counted
with multiplicity. The frequencies are proportional to their square roots.
We allow reflections when comparing triangles.

\begin{theorem}\label{thm:main}
Let $1\le i<j<k$ be fixed. The map
\[
        T\longmapsto(\lambda_i(T),\lambda_j(T),\lambda_k(T))
\]
is injective on congruence classes of triangles if and only if
$(i,j,k)=(1,2,3)$.

For every other triple there is a scalene triangle with simple first $k$
eigenvalues such that every neighborhood of it contains two nonsimilar
scalene triangles with equal eigenvalues at the three chosen indices.
\end{theorem}

The pairs may be taken on an analytic curve along which the first
$k$ levels are simple (Appendix~\ref{app:local}). The three common eigenvalues
may vary from pair to pair.

Durso \cite[Theorem~6.1]{Durso} used the wave trace to show that
the Dirichlet spectrum determines an obtuse triangle. Grieser and
Maronna \cite[Corollary~1]{GM} credit Durso with the general result
and give a proof using three heat invariants. Chang and DeTurck
\cite[Theorem~1]{CD} showed that agreement of the first $N$ eigenvalues
forces agreement of the full spectra, where $N$ may depend on the
first two eigenvalues.

Antunes and Freitas \cite[Problem~3.1(2) and \S3(b)]{AF} asked whether
the first three always suffice and gave numerical evidence for an
affirmative answer. See also Grieser and Maronna \cite[Open Problem~1]{GM},
Lu and Rowlett \cite[Conjecture~3]{LR} and Laugesen and Siudeja
\cite[Conjecture~6.46]{LS}. The computations in \cite{AF} suggested
that replacing the third eigenvalue by the fourth could destroy
uniqueness. G\'omez-Serrano and Orriols \cite[Theorem~1.1 and Remark~1.2]{GSO}
proved this for $\lambda_1,\lambda_2,\lambda_4$ and obtained an open set
of shapes with noncongruent partners after scaling.
Cavallina, Endo and Liu \cite[Theorems~I and~II]{CEL} found topological obstructions to
uniqueness. In particular, they excluded every triple containing both
$1$ and $4$, as well as infinite families arising from multiple
eigenvalues of the $30^\circ$--$60^\circ$--$90^\circ$ triangle.
In their terminology, Theorem~\ref{thm:main} says that $(1,2,3)$ is
the only hearable triple.
For each excluded triple our pairs approach a scalene triangle
where all the first $k$ levels are simple.

\subsection*{The role of the last two indices}
Dilating $T$ by $c$ multiplies its eigenvalues by $c^{-2}$.
Thus the problem on similarity classes is to distinguish shapes
by the two ratios \cite[Lemma~2.1]{CEL}
\[
            \left(\frac{\lambda_j}{\lambda_i},
                  \frac{\lambda_k}{\lambda_i}\right).
\]
If these ratios agree, scaling each triangle to make its $i$th eigenvalue
one gives equal triples. If the ratios determine shape, $\lambda_i$
recovers the size.

Berry and Wilkinson \cite{BW} studied eigenvalue crossings in
triangles. We use two crossings in the isosceles family, where modes
are even or odd under reflection. Suppose $j\le k-2$. As the apex angle
narrows, the lowest odd level occupies position $k$ between two contacts
with even levels. Tilting the base splits the double eigenvalue at
each contact. The $k$th level rises at one contact and falls at the other.

The other level in each doublet has index $k-1$ or $k+1$, outside
our triple. Thus $\lambda_i$ and $\lambda_j$ stay simple and, by
symmetry, vary only to second order in the tilt. We can compare two
small tilts at fixed $\lambda_j/\lambda_i$ by adjusting the apex angle.
The difference in $\lambda_k/\lambda_i$ changes sign between the
contacts, giving two distinct shapes with the same ratios
(Section~\ref{sec:tall}).

When $k=j+1$, a tilt at the first contact splits the two upper
levels being measured. For $j\ge3$
we instead flatten the triangle and slide its apex parallel to the base.
A ratio of gaps in the limiting one-dimensional spectrum reverses
direction. Section~\ref{sec:airy} proves this reversal for all such indices
and transfers it to triangles of positive height.

For $(1,2,3)$ write $R=\lambda_2/\lambda_1$ and $S=\lambda_3/\lambda_1$.
Up to similarity, the scalene triangles form the interior of a
disk. On its boundary lie two families of isosceles triangles and a
single point representing collapse. We follow $S$ on one boundary arc and $R$
on the other two. A winding number argument in Section~\ref{sec:geometry}
reduces global uniqueness to a sign in the scalene interior.
Section~\ref{sec:local} proves this sign and, along the way, shows
that the third eigenvalue is simple on every scalene triangle.
The accompanying supplement gives the detailed estimates, their proofs
and the programs for checking the inequalities. The counterexamples
in the first two sections are independent of these regional estimates.

\section{Nonconsecutive upper indices}\label{sec:tall}

Suppose $i<j\le k-2$. Consider an isosceles triangle whose apex is the origin and whose base has ends $(1,\pm a)$, where
\[
 \nu\ge6,\qquad \delta=\frac{\pi}{2\nu},\qquad
 a=\tan\delta,\qquad L=\log\sec\delta.
\]
Thus the apex angle is $\pi/\nu$. The parameter $\nu$ is the
Bessel order of the lowest even angular mode in the comparison sector.
Let $E_r=E_r(\nu)$ be the ordered even eigenvalues of the triangle and $O=O(\nu)$ its lowest odd eigenvalue under reflection in the horizontal axis. On the upper half these are, respectively, the eigenvalues with a Neumann condition on the median and the first eigenvalue with a Dirichlet condition there. The other sides always carry Dirichlet conditions.

As the opening decreases, the odd eigenvalue passes through position $k$ in the full spectrum. At two selected contacts with even eigenvalues, a tilt of the base moves the $k$th eigenvalue in opposite directions. The following estimates let us compare these changes while holding $E_j/E_i$ fixed.
\begin{lemma}\label{lem:tall-estimates}
For $\nu\ge6$ the following statements hold.
\begin{enumerate}
\item $E_3(6)>O(6)$, and for each fixed $m$ we have $E_m(\nu)<O(\nu)$ for all sufficiently large $\nu$.
\item Even levels at or below $O$ are simple in their parity class and have eigenfunctions with a normal derivative of constant strict sign on the open base.
\item Whenever $E_{j+1}\le O$, the ratio $E_j/E_i$ has strictly negative derivative with respect to $\nu$.
\end{enumerate}
\end{lemma}
We first use the lemma to construct equal triples, then prove its estimates. The construction requires neither uniqueness nor transversality of the crossings in the isosceles family.

\subsection{Two contacts yield equal triples}

Let $\beta$ be the first $\nu\ge6$ with $E_k=O$, and let $\alpha$ be the last point before $\beta$ with $E_{k-1}=O$. These contacts exist by Lemma~\ref{lem:tall-estimates} and continuity. Indeed $k-1\ge3$, both even levels start above $O$, and simplicity in the even space gives $E_{k-1}(\beta)<O(\beta)$. Thus $\alpha<\beta$ and
\[
 E_{k-1}<O<E_k\quad(\alpha<\nu<\beta).
\]
On the closed interval, the full eigenvalues at positions $i,j$ are the simple even eigenvalues $E_i,E_j$, and $E_{j+1}\le O$. At a contact $E_m=O$ the full eigenspace has dimension two, occupying positions $m,m+1$. The even eigenvalue is simple by the lemma, and the odd ground state is simple.

Tilt the base by applying
\[
 (x,y)\longmapsto(x+\tau y/a,\ y+a\tau x).
\]
The two slant rays are fixed, and the lengths along them are multiplied by $1+\tau,1-\tau$. For small $\tau>0$ the apex remains the unique smallest angle, uniformly on a compact neighborhood of $[\alpha,\beta]$. Thus the angle and the ratio of the adjacent lengths recover $(\nu,\tau)$ from the similarity class, allowing reflection. Figure~\ref{fig:tilt} shows the deformation and the two contacts.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth,line cap=round,line join=round]
\coordinate (P) at (0,0);
\coordinate (U) at (4.42,1.13);
\coordinate (D) at (4.42,-1.13);
\coordinate (Q) at (5.304,1.356);
\coordinate (W) at (3.536,-.904);
\fill[deepblue!5] (P)--(Q)--(W)--cycle;
\draw[black!65,dashed] (P)--(4.72,0) (U)--(D)--(W);
\draw[deepblue,thick] (P)--(Q)--(W)--cycle;
\foreach \p in {U,D,Q,W,P} \fill (\p) circle (1.18pt);
\draw[vermilion,very thick,->,shorten <=2pt,shorten >=2pt] (U)--(Q);
\draw[vermilion,very thick,->,shorten <=2pt,shorten >=2pt] (D)--(W);
\draw (1.04,0) arc (0:14.34:1.04);
\node at (1.38,.15) {$\delta$};
\node[above left,inner sep=2.2pt] at (U) {$(1,a)$};
\node[below,inner sep=3pt] at (D) {$(1,-a)$};
\node[below,inner sep=3pt] at (P) {$0$};
\begin{scope}[shift={(6.62,0)}]
\foreach \x/\p/\q/\lo/\hi/\dir in {0/\alpha/{k-1}/{k-1}/k/1,3.37/\beta/k/k/{k+1}/-1}{
\begin{scope}[shift={(\x,0)}]
\node at (1.17,1.31) {$\nu=\p$};
\draw[black!55] (.25,-1.12)--(.25,.94);
\draw[black!55,->] (.25,-1.12)--(2.36,-1.12) node[right,black] {$\tau$};
\node[below,inner sep=2pt] at (.25,-1.12) {$0$};
\draw[black!70,thick,dashed] (.25,0)--(1.99,{-0.67*\dir});
\draw[vermilion,very thick] (.25,0)--(1.99,{0.67*\dir});
\fill (.25,0) circle (1.35pt);
\node[right,inner sep=1.5pt] at (1.99,.67) {$\lambda_{\hi}$};
\node[right,inner sep=1.5pt] at (1.99,-.67) {$\lambda_{\lo}$};
\node[fill=white,inner sep=1.5pt] at (1.66,0) {\footnotesize$O=E_{\q}$};
\end{scope}}
\end{scope}
\end{tikzpicture}
\caption{The endpoints of the dashed base move along the fixed rays.
At first order in the tilt, the solid branch $\lambda_k$ rises at $\alpha$ and falls at $\beta$.}
\label{fig:tilt}
\end{figure}

At a contact of energy $\Lambda$, let $u,v$ be orthonormal even and odd eigenfunctions, with $v$ positive in the upper half. The two diagonal entries of the first variation in $\tau$ vanish by reflection. The off-diagonal entry is
\[
 c=-\int_{-a}^a (y/a)\,\partial_nu(1,y)\partial_nv(1,y)\,dy\ne0.
\]
Indeed the first normal derivative has one sign by Lemma~\ref{lem:tall-estimates}(2), and the other has opposite strict signs on the two open half-bases by the boundary point lemma.

The slants have zero normal velocity, so these are precisely the
Hadamard matrix entries. The affine pullback gives analytic forms on a fixed domain \cite[Chapter~VII]{Kato}. Differentiating the energy form minus $\Lambda$ times the mass form on the eigenspace and integrating by parts gives $-\int_{\partial T} V_n\partial_nu\partial_nv$ for velocity $V$. Dirichlet eigenfunctions on convex polygons belong to $H^2$ \cite{Grisvard}, so this identity follows by density or the divergence theorem on each side. The derivatives of the two branches are the eigenvalues of the compression, as follows by differentiating an orthonormal frame for the isolated cluster. Consequently for positive $\tau$ the levels are $\Lambda\pm |c|\tau+O(\tau^2)$. The selected $k$th level is the upper one at $\alpha$ and the lower one at $\beta$.

Write $\mathcal R=\log(\lambda_j/\lambda_i)$ and $\mathcal S=\log(\lambda_k/\lambda_i)$ as functions of $(\nu,\tau)$. The simple lower levels give $\mathcal R_\nu<0$ and $\mathcal R_\tau=0$ at $\tau=0$ throughout the compact interval. For every $z\in[\mathcal R(\beta,0),\mathcal R(\alpha,0)]$ the equation $\mathcal R(\nu,\tau)=z$ has a continuous solution $\nu=N(z,\tau)$ near the interval for all sufficiently small $|\tau|$. Indeed strict decrease extends slightly past the endpoints, uniformly for small tilts. By the implicit function theorem and reflection, $N(z,\tau)=N(z,0)+O(\tau^2)$ uniformly.

At each endpoint level $z$, the $O(\tau^2)$ change of $\nu$ changes $\mathcal S$ by $O(\tau^2)$ by affine min--max comparison, including at a crossing. It follows that
\[
 \mathcal S(N(z,2\tau),2\tau)-\mathcal S(N(z,\tau),\tau)
\]
has opposite strict signs at the two ends for every sufficiently small positive $\tau$. By continuity it vanishes at an intermediate $z$. The resulting triangles have the same two ratios and different positive tilts, so they are scalene and nonsimilar. Scaling each triangle by the square root of its own $i$th eigenvalue makes both selected triples equal to $(1,e^z,e^{\mathcal S})$. Varying $\tau$ gives continuum many distinct pairs, since their unordered sets of tilts are distinct.
Letting the tilts tend to zero leads back to the isosceles family.
To obtain pairs approaching a scalene triangle, Appendix~\ref{app:local}
uses the arc of constant $\lambda_j/\lambda_i$ between the two positive
tilts.

\subsection{Sector comparison}

We use the elementary estimates
\begin{equation}\label{eq:trig}
 \nu L<.21,\qquad e^{2L}<1.072,\qquad
 L<\frac4{3\nu^2},\qquad \delta\tan\delta<\frac8{3\nu^2}.
\end{equation}
Indeed $L/\delta$ is increasing, $\sec^2(\pi/12)=8-4\sqrt3<1.072<e^{.07}$, and $\tan\theta\le\theta\sec^2\delta$ on $[0,\delta]$.

The upper half lies between circular sectors of radii $1$ and $\sec\delta$. The odd trial $r^\nu(1-r)\sin(2\nu\theta)$ on the smaller sector, extended by zero, and angular Poincar\'e give
\begin{equation}\label{eq:odd}
 4\nu^2\cos^2\delta\le O\le
 P(\nu):=\frac{(2\nu+3)(2\nu+4)(5\nu+1)}{2(2\nu+1)}
 <8\nu^2,\qquad
 1.072 P(\nu)<(12\nu/5+\pi)^2.
\end{equation}
For the two strict bounds, multiply by $2(2\nu+1)$ and expand the differences in $\nu-6$. Even replacing $\pi$ by $3.14$ gives positive coefficients. For any fixed $m$ take the first $m$ Dirichlet sines on $3/4<r<1$, multiplied by $\cos(\nu\theta)$ and extended by zero. The quotient on their span is at most $16\nu^2/9+64\pi^2m^2/3$, eventually below $O$.

Write $b_r=j_{\nu,r}$ for the positive zeros of $J_\nu$. Then
\begin{equation}\label{eq:zero}
 b_1>\nu+\pi/2,\qquad b_{r+1}-b_r>\pi.
\end{equation}
In fact $J_\nu$ is positive and increasing up to $\nu$ by $(xJ_\nu')'=(\nu^2/x-x)J_\nu$ and the behavior at zero. For $y=\sqrt{x}J_\nu(x)$,
\[
 y''+\left(1-\frac{\nu^2-1/4}{x^2}\right)y=0.
\]
Comparison with the unit oscillator from $x=\nu$ proves the first bound, and Dirichlet Poincar\'e between zeros gives the second.

For any even level $E_r=K^2\le O$, separation in the sectors and domain comparison give
\begin{equation}\label{eq:band}
 b_r\cos\delta\le K\le b_r<3\nu,\qquad K>\nu .
\end{equation}
The form inclusions here extend functions by zero only through Dirichlet arcs or the Dirichlet base, keeping the Neumann median on the same ray. Higher even angular frequencies are at least $3\nu$, so their larger-sector energies exceed $9\nu^2\cos^2\delta>8\nu^2$. This identifies the radial index for the lower bound. The upper bound uses the first $r$ radial trials in the lowest angular channel. The last two inequalities follow from \eqref{eq:trig}--\eqref{eq:zero}, using $b_r-K\le Lb_r<4/\nu$.

\subsection{Simplicity and the normal derivative}

We first bound the energy in all but the lowest angular mode.
This gives simplicity. Far enough inside the sector, the higher
modes are exponentially small, so the first mode fixes the sign
there. We then carry that sign to the base.

Use $s=\log r$. The sides of the half-triangle lie on $\theta=0$, $\theta=\delta$ and $s=\ell(\theta)=\log\sec\theta$. In the sector $s<0$ write
\[
 u=w(s)\phi_1(\theta)+\sum_{\substack{m\ge3\\m\ {\rm odd}}}q_m(s)\phi_m(\theta),
 \qquad \phi_m=\sqrt{2/\delta}\cos(m\nu\theta).
\]
Each coefficient solves $q''=(m^2\nu^2-K^2e^{2s})q$, with the finite-energy condition at $-\infty$. In particular $w$ is a multiple of $J_\nu(Ke^s)$. Denote the sector masses of the first and remaining components by $M_0,M_h$, and the mass of the outer cap $0<s<\ell(\theta)$ by $M_c$. Mass uses weight $e^{2s}$, whereas energy is unweighted. Let $H$ be the sector energy of the higher components and put $D=H-K^2M_h$. In this cap denote the angular and radial energies by $B,Z$, respectively.

One-ended Poincar\'e along each radius gives $K^2M_c\le4K^2e^{2L}L^2 Z/\pi^2< Z/4$ for nonzero $u$. Here $Z>0$ since otherwise $u$ vanishes on the open outer part and hence everywhere. The equation tested on $u$, with integration by parts for the first coefficient, gives
\begin{equation}\label{eq:cap}
 D+B+\tfrac34 Z\le -w(0)w'(0),\qquad
 w(0)^2\le \overline L Z,\qquad
 \overline L=\int_0^\delta\ell\phi_1^2\,d\theta<\tfrac2{15}L .
\end{equation}
The trace bound follows by integrating $u_s$ from the base and applying Cauchy--Schwarz. Since $\tan\theta/\theta$ increases, $\ell(\theta)\le L(\theta/\delta)^2$. The normalized second moment is $1/3-2/\pi^2<2/15$. We have $D\ge0$ because $H\ge9\nu^2 M_h$. Thus the functional $u\mapsto w(0)$ is injective on the even eigenspace. This proves simplicity. Choose $w(0)>0$ and put $p=-w'(0)>0$. Relation \eqref{eq:cap}, maximizing $p\sqrt{\overline L Z}-3Z/4$, gives
\begin{equation}\label{eq:small}
 D+B\le \overline L p^2/3,\qquad
 Z\le16\overline Lp^2/9,\qquad w(0)/p\le4\overline L/3 .
\end{equation}

At $s_0=-1/(2\nu)$ we have $w(s_0)>.35p/\nu$. Indeed $W(x)=w(-x/\nu)$ satisfies $W''+7W=(8-K^2e^{-2x/\nu}/\nu^2)W$. On $[0,1/2]$ both the free solution from positive initial data and the sine kernel are positive in the interior. Up to a hypothetical first zero the forcing is nonnegative, precluding such a zero. The initial slope term alone gives $W(1/2)\ge(p/\nu)\sin(\sqrt7/2)/\sqrt7$.

For $\gamma_m=\sqrt{m^2-8}$, integrating the equation for $q_m$ up to any $s\le0$ gives
\[
 q_m(s)q'_m(s)\ge\int_{-\infty}^s
 \big((q'_m)^2+\nu^2\gamma_m^2q_m^2\big)\,d\sigma
 \ge\nu\gamma_m q_m(s)^2 .
\]
In particular $|q_m(s_0)|\le e^{-\gamma_m/2}|q_m(0)|$ and $\sum\nu\gamma_mq_m(0)^2\le D$. Since $|\phi_m|\le m\phi_1$ for odd $m$, the entire remaining sum on this section is bounded by
\[
 \frac{p}{\nu}\phi_1
 \left(\frac{\nu\overline L}{3}\sum_{m\ge3,\ m\ {\rm odd}}
         \frac{m^2 e^{-\gamma_m}}{\gamma_m}\right)^{1/2}
 <.2\frac{p}{\nu}\phi_1 .
\]
The series is at most $9/e+(5/4)\sum_{m\ge5} m2^{-m}<4$ since $\gamma_m\ge.8m$ for $m\ge5$. This also gives absolute uniform convergence. Thus $u$ is positive on this section away from the Dirichlet side.

In the remaining strip $s_0<s<\ell(\theta)$, its negative part has zero trace at both radial endpoints. The radial intervals have length at most $1/(2\nu)+L<.71/\nu$ by \eqref{eq:trig}, so their Dirichlet Poincar\'e constant is at least $\pi^2\nu^2/.71^2>K^2e^{2L}$. Testing with the negative part proves nonnegativity. Even reflection, the strong minimum principle and the boundary point lemma prove the strict sign of the normal derivative on the entire open base.

\subsection{Where the even branch starts}

For $K^2=E_r\le O$, the first radial coefficient continued past the unit circle has its next zero at $s_*=\log(b_r/K)\in(0,L]$, by \eqref{eq:zero}--\eqref{eq:band} and $w(0)>0$. For $r>1$ we have $K>b_r-4/\nu>b_r-\pi>b_{r-1}$, so there is no intervening zero. The coefficient is positive and concave up to that zero since $K>\nu$. Consequently
\begin{equation}\label{eq:extension}
 0<s_*\le w(0)/p\le4\overline L/3<8L/45 .
\end{equation}

At $\nu=6$ use the sharper odd trial $r^8(1-r)(5-4r)\sin(12\theta)$ on the unit sector. Its quotient is $946946/3349<16.82^2$. If $E_3\le O$, \eqref{eq:extension} gives
\[
 b_3 < 16.82 \exp((8/45)(.21/6)) < 16.82\cdot1.007 <16.95 .
\]
But $J_6(16.95)>0$. For a reproducible rational check with $x=16.95$, put $u_0=1$, $u_l=-x^2u_{l-1}/(4l(l+6))$. The sum through $l=29$ exceeds $19/10^6$ by rational arithmetic, and the remaining alternating tail is positive. This series equals $6!(2/x)^6 J_6(x)$. There can be at most three zeros up to $x$, because $b_1>6+\pi/2$ and every spacing there exceeds $16\pi/15$ by the oscillator comparison with $1-(36-1/4)/x^2<(15/16)^2$. The positive sign therefore leaves at most two zeros, a contradiction. This proves $E_3(6)>O(6)$.

\subsection{The order of the lower ratios}

Assume $E_{j+1}\le O$. By \eqref{eq:odd}--\eqref{eq:band},
\begin{equation}\label{eq:lowerband}
 b_j<b_{j+1}-\pi\le \sec\delta\,\sqrt{P(\nu)}-\pi<12\nu/5 .
\end{equation}
The unused index between $j$ and $k$ supplies the full zero spacing needed in this estimate. In particular for $r=i,j$ we now have $K^2=E_r<6\nu^2$.

We compare the logarithmic derivatives
\[
 Q_r=\frac{\nu E_r'}{2E_r},\qquad A_r=\frac{\nu b_r'}{b_r},
\]
where primes denote $\nu$ derivatives. Write $T$ for the total angular energy of the half-triangle and $M=M_0+M_h+M_c$ for its mass. Angular dilation $(r,\theta)\mapsto(r,(1+t)\theta)$ differentiates the Rayleigh quotient at zero to $-2T/M$. The normal velocity is correct on the slants for changing the opening, but on the base it is $-y\theta$. Thus
\begin{equation}\label{eq:shape}
 Q_r=\frac{T}{K^2 M}+\frac{1}{2K^2 M}
 \int_0^a y\arctan(y)\,|\partial_n u(1,y)|^2\,dy .
\end{equation}
This follows from the same first variation on the reflected domain restricted to the even space, using $\nu\partial_\nu=-\delta\partial_\delta$. The angular velocity field is Lipschitz at the apex. Dilation about the apex gives $\int_0^a |\partial_n u|^2\,dy=2K^2 M$, so the correction is between zero and $\delta\tan\delta$.

Extend $w$ to $s_*$, with mass $M_*=\int_{-\infty}^{s_*}e^{2s}w^2\,ds$. Differentiating the first-channel radial eigenvalue on a sector of fixed radius $e^{s_*}$ at the current parameter gives
\[
 A_r=\frac{\nu^2\int_{-\infty}^{s_*}w^2\,ds}{K^2 M_*}\in(0,1).
\]
The corresponding fraction for $w$ restricted to $s<0$ is at least $A_r$ because the weight $e^{2s}$ increases. It is at most $A_r M_*/M_0$. Moreover the identity
\[
 (w')^2+(K^2e^{2s}-\nu^2)w^2
 =2K^2\int_{-\infty}^{s}e^{2t}w(t)^2\,dt
\]
at $s=0$ gives $p^2\le2K^2M_0$. By \eqref{eq:small} and \eqref{eq:extension},
\[
 \frac{M_*-M_0}{M_0}
 \le \frac{e^{2L}s_* w(0)^2}{M_0}
 \le 2e^{2L}K^2(8L/45)^3 < \frac1{5\nu^4}.
\]

On the higher modes $H\ge9\nu^2 M_h$, so $H\le3D$ and their angular energy alone exceeds $K^2 M_h$ when $M_h>0$. By \eqref{eq:small},
\[
 H+B\le3(D+B)\le 2\overline L K^2 M_0,
 \qquad M_c\le Z/(4K^2)\le(8/9)\overline L M_0.
\]
Combining the bounds gives
\[
 A_r-\frac{1}{5\nu^2}
 < \frac{A_r}{1+(8/9)\overline L}
 \le \frac{T}{K^2M}
 \le A_r+\frac1{5\nu^4}+2\overline L
 < A_r+\frac{2}{5\nu^2}.
\]
In particular \eqref{eq:trig} and \eqref{eq:shape} imply
\begin{equation}\label{eq:compare}
 Q_i-Q_j>A_i-A_j-\frac{10}{3\nu^2}.
\end{equation}

We finish with an elementary lower bound on the gap for the sector. By the Bessel zero derivative formula and the integral representation of $K_0$ \cite[10.21.17 and 10.32.9]{DLMF},
\[
 A_r=F_\nu(b_r),\qquad
 F_\nu(x)=2\nu\int_0^\infty\!\!\int_0^\infty
 e^{-2x\sinh t\cosh v-2\nu t}\,dv\,dt.
\]
Set $u=\sinh t$. Using $\operatorname{arsinh}u\le u$ and
$(1+u^2)^{-1/2}\ge e^{-u/2}$, the latter by differentiating $\log(1+u^2)$, gives
\[
 \begin{aligned}
 -F_\nu'(x)
 &\ge4\nu\int_0^\infty\!\!\int_0^\infty
 u\cosh v\,e^{-2(x\cosh v+\nu+1/4)u}\,du\,dv\\
 &=\nu\int_0^\infty \frac{\cosh v\,dv}{(x\cosh v+\nu+1/4)^2}
 =\nu\int_0^{\pi/2}\frac{dz}{(x+(\nu+1/4)\cos z)^2}\\
 &\ge\frac{\pi\nu/2}{(x+(2/\pi)(\nu+1/4))^2}
 >\frac1{6\nu}\qquad (0<x<12\nu/5).
 \end{aligned}
\]
The substitution is $\sin z=\tanh v$, followed by Jensen's inequality and $\pi>3.14$. Differentiation is justified by exponential domination at any smaller positive $x$.

By \eqref{eq:lowerband}, on the interval $[b_i,b_j]$ the oscillator coefficient is at most $1-(143/144)(5/12)^2<(15/16)^2$. Thus $b_j-b_i>16\pi/15$ and
\[
 A_i-A_j>\frac{16\pi}{90\nu}>\frac{10}{3\nu^2}
 \qquad(\nu\ge6).
\]
By \eqref{eq:compare}, $Q_i>Q_j$, so $(E_j/E_i)^\prime<0$ as claimed.

\section{Consecutive upper indices}\label{sec:airy}

Now suppose $1\le i<j$, $j\ge3$ and $k=j+1$. The two-contact construction in Section~\ref{sec:tall} would affect both upper observed eigenvalues. We instead vary the apex of a thin triangle. Its spectral gaps converge, after rescaling, to those of a one-dimensional Schr\"odinger operator. We show that the ratio of the two relevant gaps has an interior minimum, then transfer the resulting nonuniqueness to triangles of positive height.

\subsection{The one-dimensional limit}

Take vertices $(0,0),(1,0),(a,h)$, where $a=1-b$, $0<b<1/2$. Set
\[
 V_b(x)=\max\{-x/a,\ x/b\}.
\]
The slopes record how fast the height decreases on either side of the
apex (Figure~\ref{fig:tent}). Let $\mu_n(b)$ be the ordered eigenvalues of $-d^2/dx^2+V_b$ on the line. The potential tends to infinity at both ends, so the resolvent is compact. Uniqueness of the decaying solutions gives simplicity of every eigenvalue. The forms have a common domain and depend analytically on $b$ in $(0,1/2)$. For each fixed $n$, locally uniformly in $b$,
\begin{equation}\label{eq:thin}
 \lambda_n=\pi^2 h^{-2}+(2\pi^2)^{2/3}h^{-4/3}\big(\mu_n(b)+o(1)\big).
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth,line cap=round,line join=round]
\draw[black!38,densely dashed] (0,0)--(0,1.20) (5.6,0)--(5.6,1.20)
 (3.82,-1.09)--(3.82,2.29);
\filldraw[deepblue,fill=deepblue!5,thick] (0,1.20)--(3.82,2.29)--(5.6,1.20)--cycle;
\draw[black!60,dashed] (3.82,1.2)--(3.82,2.29) node[midway,left,text=black] {$h$};
\fill (3.82,2.29) circle (1.25pt) node[above] {$(a,h)$};
\draw[black!55] (0,.64)--(3.82,.64) node[midway,fill=white,text=black,inner sep=2pt] {$a$}
 --(5.6,.64) node[midway,fill=white,text=black,inner sep=2pt] {$b$};
\draw[black!55,->] (-.2,-1.09)--(5.95,-1.09) node[right,text=black] {$x$};
\draw[black!55,->] (3.82,-1.19)--(3.82,.11) node[above,text=black,inner sep=1pt] {$V_b$};
\draw[deepblue,very thick] (0,0)--(3.82,-1.09)
 node[midway,above right,inner sep=1.8pt] {$-x/a$};
\draw[vermilion,very thick] (3.82,-1.09)--(5.6,0)
 node[midway,right,inner sep=6pt] {$x/b$};
\fill (3.82,-1.09) circle (1.25pt) node[below,inner sep=2pt] {$0$};
\begin{scope}[shift={(7.73,-.93)}]
\node at (2.62,3.25) {$\displaystyle\frac{\mu_4(b)-\mu_2(b)}{\mu_3(b)-\mu_2(b)}$};
\draw[black!65,->] (0,0)--(5.79,0) node[right,text=black] {$b$};
\draw[black!65,->] (0,0)--(0,3.25);
\foreach \y/\lab in {.24/1.83,.96/1.86,1.68/1.89,2.40/1.92}
 \draw[black!60] (-.08,\y)--(0,\y) node[left=2pt,text=black] {\footnotesize$\lab$};
\draw[black!50,dashed] (0,.96)--(4.0022,.96);
\draw[vermilion,very thick] plot[smooth,tension=.68] coordinates {
  (0.00000,1.53132)
  (0.13250,1.52984)
  (0.26500,1.52591)
  (0.39750,1.51927)
  (0.53000,1.50946)
  (0.66250,1.49592)
  (0.79500,1.47802)
  (0.92750,1.45502)
  (1.06000,1.42613)
  (1.19250,1.39051)
  (1.32500,1.34734)
  (1.45750,1.29581)
  (1.59000,1.23529)
  (1.72250,1.16541)
  (1.85500,1.08618)
  (1.98750,0.99819)
  (2.12000,0.90277)
  (2.25250,0.80212)
  (2.38500,0.69942)
  (2.51750,0.59874)
  (2.65000,0.50502)
  (2.78250,0.42370)
  (2.91500,0.36040)
  (3.04750,0.32050)
  (3.18000,0.30869)
  (3.31250,0.32855)
  (3.44500,0.38227)
  (3.57750,0.47041)
  (3.71000,0.59178)
  (3.84250,0.74346)
  (3.97500,0.92088)
  (4.10750,1.11801)
  (4.24000,1.32760)
  (4.37250,1.54149)
  (4.50500,1.75098)
  (4.63750,1.94721)
  (4.77000,2.12165)
  (4.90250,2.26648)
  (5.03500,2.37506)
  (5.16750,2.44232)
  (5.30000,2.46511)
};
\foreach \x/\lab in {2.04163/b_1,4.00223/b_2}{
 \draw[black!60,densely dashed] (\x,.96)--(\x,0) node[below,text=black] {$\lab$};
 \fill (\x,.96) circle (1.55pt);}
\node[below] at (0,0) {$0$};
\draw (5.30,.06)--(5.30,-.06) node[below,inner sep=2pt] {$\tfrac12$};
\end{scope}
\end{tikzpicture}
\caption{The thin triangle and its limiting potential, with the same
horizontal scale. At right, the limiting gap ratio for $(2,3,4)$
takes the same value at two apex positions. The plot illustrates
the argument numerically.}
\label{fig:tent}
\end{figure}

For fixed $b$ this is the linear case of Friedlander and Solomyak's
narrow-strip asymptotic, including the extension to vanishing endpoint
widths \cite[Theorem~1.1 and \S6]{FS}. See also Ourmi\`eres-Bonafos
\cite{OB} for asymptotic expansions on flat triangles. We give the
variational argument for uniformity on compact $b$-intervals. Write $d=(h^2/(2\pi^2))^{1/3}$ and rescale coordinates by $(x,y)\mapsto(a+dx,hy)$. Extend by zero to the strip $\mathbb R\times(0,1)$. The height in the new domain is $(1-d V_b)_+$ and the form giving $d^2(\lambda_n-\pi^2/h^2)$ is
\[
 q_d[u]=\|u_x\|^2+(2\pi^2d)^{-1}\big(\|u_y\|^2-\pi^2\|u\|^2\big).
\]
The second term dominates $\int V_b |u|^2$ by the one-dimensional Dirichlet inequality and $(1-d V_b)^{-2}\ge1+2d V_b$ inside the triangle.

Work along any sequence $d\to0$, $b\to b_0\in(0,1/2)$. Approximate the span of the first $n$ eigenfunctions at $b_0$ in form norm by smooth compactly supported trials. Multiply these by the positive normalized first sine of each actual vertical interval. On their support the width tends uniformly to one, its derivative is $O(d)$ almost everywhere, and the vertical contribution converges uniformly to the potential $V_{b_0}$. Fiber normalization makes the horizontal cross term vanish, leaving a correction $O(d^2)$ to horizontal energy. This proves the upper bound.

For the lower bound the first $n$ orthonormal eigenfunctions of $q_d$ are bounded in $H^1$ and tight in $L^2$ since $V_b\ge |x|$. Their squared norms perpendicular in the vertical variable to the first sine on $(0,1)$ are at most $(2d/3)q_d[u]$, by the gap on that fixed interval. A simultaneous subsequence converges strongly in $L^2$ to orthonormal axial profiles times the first sine. For every linear combination, lower semicontinuity of horizontal energy and the potential estimate, first on compact intervals, give at least the limiting one-dimensional form. Min--max proves the lower bound. This proves \eqref{eq:thin} uniformly on compact $b$-intervals for each fixed finite block of eigenvalues. No derivative of the asymptotic expansion is used here.

\subsection{The derivative of the limiting gap ratio}

Put
\[
 f(x)=\frac{\operatorname{Ai}(-x)}{\operatorname{Ai}(0)},\quad
 g(x)=-\frac{f(x)f'(x)}{f'(x)^2+xf(x)^2},\quad
 \zeta(x)=\tfrac23 x^{3/2}.
\]
For $x\ge0$ let $\phi(\zeta(x))$ be the continuous argument of $f'(x)+\mathrm i\sqrt{x} f(x)$ starting from zero. The equation $f''=-xf$ gives
\begin{equation}\label{eq:phase}
 \phi'(t)=1+\frac{\sin(2\phi(t))}{6t},\qquad
 \sin(2\phi(\zeta(x)))=-2\sqrt{x}\,g(x).
\end{equation}
The phase is strictly increasing. For $t>1/6$ this follows immediately, and for smaller positive $t$ both $f,f'$ are positive by the elementary bounds below.

Writing $S_n=\zeta(\mu_n)$, $X_n=b^{2/3}\mu_n$, $Y_n=a^{2/3}\mu_n$, we get
\begin{equation}\label{eq:quant}
 \phi(a S_n)+\phi(b S_n)=n\pi.
\end{equation}
Indeed the decaying solutions are proportional to $\operatorname{Ai}(-a^{-1/3}x-Y_n)$ on the left and $\operatorname{Ai}(b^{-1/3}x-X_n)$ on the right. Equality of value and derivative at zero up to the two multipliers requires
\[
 a^{-1/3} f'(Y_n) f(X_n)+ b^{-1/3} f'(X_n) f(Y_n)=0 .
\]
Multiplication by $(ab)^{1/3}\sqrt{\mu_n}$ identifies the sine condition, including zeros of $f$. The phase sum increases from zero to infinity, identifying the roots in order. In particular $S_n$ stays bounded as $b\downarrow0$ for each fixed $n$.

At a root, \eqref{eq:quant} gives $\sin(2\phi(aS))=-\sin(2\phi(bS))$. The partial derivatives of its left side with respect to $S$ and $b$ are therefore $1$ and $\sin(2\phi(bS))/(6ab)$, respectively. Implicit differentiation, followed by \eqref{eq:phase}, yields
\begin{equation}\label{eq:muprime}
 \mu_n'(b)=\frac{g(X_n)}{3ab^{2/3}}.
\end{equation}
For the rest of this section, set $\Delta(b)=\mu_j-\mu_i$ and $\mathcal G(b)=(\mu_k-\mu_i)/\Delta(b)$, the ratio of the two limiting gaps. Figure~\ref{fig:tent} shows
the case $(2,3,4)$. By \eqref{eq:muprime}, $\mathcal G'$ has the sign of
\begin{equation}\label{eq:secants}
 \frac{g(X_k)-g(X_j)}{X_k-X_j}
 -\frac{g(X_j)-g(X_i)}{X_j-X_i}.
\end{equation}
With $\sigma=f'(0)\in(.7290106,.7290116)$, direct differentiation gives $g''(0)=(5\sigma^3-2)/\sigma^5<0$. As all three $X_n$ tend to zero, $\mathcal G'<0$ for small positive $b$.

\subsection{A supporting tangent for the Airy expression}

The sign in \eqref{eq:secants} is positive if a tangent at $X_j$ lies strictly below the graph at both $X_i$ and $X_k$. The following single tangent will work for every $i<j$ with $j\ge3$.
\begin{lemma}\label{lem:airy-tangent}
Let $z=2.93$ and $\ell(x)=g(z)+g'(z)(x-z)$. Then $g(x)>\ell(x)$ for all $x\in[0,3.8]\setminus\{z\}$.
\end{lemma}
\begin{proof}
All decimal bounds in the proof are exact rational numbers. We first record the signs of $(f,f')$.
\[
\begin{array}{c|rrrrrr}
 x &1&1.1&2&2.4&3.2&3.8\\ \hline
 f &+&+&+&-&-&-\\
 f'&+&-&-&-&-&+
\end{array}
\]
With $H=f'/f$, the other needed inequalities are
\[
 \begin{gathered}
 1.10<H(z)<1.11,\quad -.27<g(z)<-.26,\quad .47<g'(z)<.48,\\
 .15<H(3.2)<.16,\qquad .23<g(3.8)<.24 .
 \end{gathered}
\]
These bounds follow from short power-series estimates. Let $U_p,V_p$ solve $y''=pxy$ with respective initial data $(1,0),(0,1)$ at zero. Start their series with $x^r$, for $r=0,1$ respectively, and replace the term of degree $n$ by that term times $p x^3/((n+3)(n+2))$ to get the next one. For $p=\pm1$ and $0<x\le5$ retain 21 terms and bound each tail in value and derivative by its last retained absolute term, since the subsequent ratios are less than $1/2$. Positivity and decrease of $\operatorname{Ai}$ on the positive axis give
\[
 U_+'(5)/V_+'(5)<\sigma<U_+(5)/V_+(5).
\]
This yields the asserted interval for $\sigma$. Substituting $f=U_-+\sigma V_-$ gives all entries above by rational arithmetic.

Any two zeros of $f$ on $[0,3.8]$ are separated by at least $\pi/\sqrt{3.8}$ by Poincar\'e. There is exactly one zero $A$ there, in $(2,2.4)$. Indeed partition at the tabulated points and at zero. Each resulting subinterval is shorter than the separation bound, so a zero occurs exactly where the signs at its ends differ. By $f''=-xf$, the derivative has just two zeros $B_1\in(1,1.1)$ and $B_2\in(3.2,3.8)$.

On $[0,.25]$, $H'=-x-H^2$ and $0<H\le\sigma$ yield
\[
 H+x/H\ge .72-(.73)^2x-x^2/2+x/.73\ge.72 .
\]
Hence $g\ge-25/18>\ell(.25)$. On $[.25,B_1]$, $g\ge-1/(2\sqrt x)\ge-1>\ell(1.1)$. On $[B_1,A]$ we have $g\ge0>\ell(A)$.

For $A<x\le3.8$, put $P=x+H^2$. Then
\[
 g'=(x-H^2)/P+H/P^2,\qquad
 P^2g''=4HxP+5H^2-x-2H/P.
\]
On $(A,3.2]$, $H>.15$, hence $4HxP>1.2x$ and $5H^2-2H/P\ge5H^2-H\ge-.05$. Strict convexity proves the tangent claim there. On $[3.2,B_2]$ we have $0\le H<.16$, so $g'>.9>\ell'$. On $[B_2,3.8]$ we have $H\le0$ and
\[
 P^2g''\le(5-8x^{3/2})H^2-x+1/\sqrt{x}<0.
\]
This uses $P\ge2\sqrt{x}|H|$. Both endpoint differences from the line are positive since $g(3.8)>.23>\ell(3.8)$. Concavity completes the proof.
\end{proof}

\subsection{From the limiting minimum to equal triples}

Prescribe $X_j=z$. As $A<z<B_2$, the phase $\phi(\zeta(z))$ lies between $\pi$ and $3\pi/2$. For $j\ge3$ there is a unique $Y_j$ satisfying
\[
 \phi(\zeta(Y_j))=j\pi-\phi(\zeta(z))>3\pi/2,
\]
so $Y_j>B_2>3.2$. Choosing $b=\zeta(z)/(\zeta(z)+\zeta(Y_j))$ realizes this level with $b<1/2$ by \eqref{eq:quant}. In particular $S_j>\tfrac23(5.01+5.72)$ by squaring the two power bounds. Let $q=S_{j+1}/S_j$. Integrating \eqref{eq:phase} on both phase increments gives
\[
 \pi\ge S_j(q-1)-\tfrac13\log q\ge (S_j-\tfrac13)(q-1).
\]
Thus $X_{j+1}=zq^{2/3}<3.8$ by $\pi<22/7$. Since $0<X_i<X_j<X_{j+1}<3.8$, Lemma~\ref{lem:airy-tangent} puts the right secant slope strictly above $g'(X_j)$ and the left secant slope strictly below it. Hence \eqref{eq:secants} is positive here.

Together with $\mathcal G'<0$ for small $b$, this gives a compact interval on which $\mathcal G$ has an interior minimum strictly below both endpoint values. Take a regular value between the minimum and the smaller endpoint value, which is possible by analyticity. There are two distinct interior points $b_1,b_2$ of that level with $\mathcal G'(b_l)\ne0$.

Write $h=(\epsilon s)^{3/2}$ with $s>0$. By \eqref{eq:thin}, the rescaled ratio map
\[
 F_\epsilon(b,s)=
 \frac{\pi^2}{\epsilon(2\pi^2)^{2/3}}
 \left(\frac{\lambda_j}{\lambda_i}-1,\frac{\lambda_k}{\lambda_i}-1\right)
 \quad\longrightarrow\quad s\Delta(b)(1,\mathcal G(b))
\]
converges locally uniformly. At $(b_l,1/\Delta(b_l))$ the two limiting images coincide and the Jacobians $-s\Delta^2 \mathcal G'$ are nonzero. Choose disjoint small closed disks of local invertibility. A common smaller ball about the target lies in both images and is separated from both boundary images. The two local Brouwer degrees there are nonzero and persist by uniform convergence \cite[Chapter~1]{Deimling}. Every target in that ball therefore has two preimages under $F_\epsilon$ for all sufficiently small fixed $\epsilon>0$. These are triangles of positive height with exactly equal ratios.

For small $\epsilon$ the base is the unique longest side, and
$b<1/2$ distinguishes its ends. The triangles are therefore scalene
and nonsimilar, even allowing reflection. Rescale to $\lambda_i=1$
to obtain equal triples.
Here the two shapes lie in disjoint disks. Appendix~\ref{app:local}
instead follows a single level curve of $\lambda_j/\lambda_i$ to find
pairs arbitrarily close to the same scalene shape.

\section{Global uniqueness from three boundary arcs}\label{sec:geometry}

We now consider
\[
 F=(R,S)=\left(\frac{\lambda_2}{\lambda_1},\frac{\lambda_3}{\lambda_1}\right)
\]
on the space of triangle shapes, where similarity includes reflection.
The boundary consists of the two isosceles families and the degenerate limit.
We divide it into three arcs and use a different monotone coordinate on
one of them. The following winding argument then reduces global
injectivity to positive local orientation in the scalene interior (Figure~\ref{fig:arcs}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth,line cap=round,
 directed/.style={very thick,postaction={decorate},decoration={markings,mark=at position .52 with {\arrow{Stealth[length=5.7pt]}}}}]
\coordinate (E) at (0,0);
\coordinate (V) at (2.85,-1.19);
\coordinate (L) at (5.7,0);
\fill[deepblue!4] (E) .. controls (1,-1) and (1.9,-1.19) .. (V)
 .. controls (3.8,-1.19) and (4.7,-1) .. (L)
 .. controls (4.18,1.55) and (1.52,1.55) .. (E);
\draw[directed,vermilion] (E) .. controls (1,-1) and (1.9,-1.19) .. (V);
\draw[directed,pine,dash pattern=on 4pt off 2pt] (V)
 .. controls (3.8,-1.19) and (4.7,-1) .. (L);
\draw[directed,deepblue] (L) .. controls (4.18,1.55) and (1.52,1.55) .. (E);
\foreach \p in {E,V,L} \fill (\p) circle (1.38pt);
\node at (2.85,0) {Scalene triangles};
\node[left,inner sep=4pt] at (E) {Equilateral};
\node[right,inner sep=4pt] at (L) {Collapse};
\node[below,inner sep=3pt] at (V) {$\nu=6$};
\node[vermilion] at (1.15,-1.18) {$A$};
\node[pine] at (4.55,-1.18) {$B$};
\node[deepblue,above] at (2.85,1.17) {$C$};
\begin{scope}[shift={(8.20,0)}]
\foreach \y/\cl/\lab/\lo/\hi/\coord/\ord in
{.86/vermilion/A/3/6/S/increases,0/pine/B/6/\infty/R/decreases,-.86/deepblue/C/1/3/R/increases}{
\node[\cl] at (0,\y) {$\lab$};
\node[anchor=west] at (.46,\y) {$\nu:\ \lo\to\hi$};
\node[anchor=west] at (2.74,\y) {$\coord$ \ord};
}
\end{scope}
\end{tikzpicture}
\caption{The disk of shapes, before applying the ratio map.
The apex angle on its boundary is $\pi/\nu$. The tall isosceles
family traces $A$ and $B$ and the broad family traces $C$.
On $A$ only $S$ needs to be monotone.}
\label{fig:arcs}
\end{figure}

\begin{lemma}[Three boundary arcs]\label{lem:arcs}
Let $F:D\to\mathbb R^2$ be continuous on a closed oriented topological disk and an orientation-preserving local homeomorphism on its interior. Suppose the boundary, in positive order, consists of three arcs with the following endpoint images and monotonicity properties in target coordinates $(x,y)$.
\begin{center}
\begin{tabular}{cll}
$A$ & $(u,e)$ to $(v,d)$ & $y$ strictly increases,\\
$B$ & $(v,d)$ to $(l,f)$ & $x$ strictly decreases,\\
$C$ & $(l,f)$ to $(u,e)$ & $x$ strictly increases.
\end{tabular}
\end{center}
Then $F$ is one-to-one on the closed disk.
\end{lemma}

\begin{proof}
Write the three images as graphs $x=a(y)$, $y=b(x)$ and $y=c(x)$, respectively. Their union $\Gamma$ is closed and has empty interior. Off $\Gamma$, the winding number counts interior preimages.
Their set is compact and discrete, and each local degree is $+1$
\cite[Chapter~1]{Deimling}.

Take $(x,y)$ outside $\Gamma$ and outside the horizontal and vertical lines through the three endpoint images. Count signed crossings of the upward vertical ray from $(x,y)$, taking leftward crossings as positive. The contribution from $B$ is $+1$ if $l<x<v$ and $y<b(x)$, otherwise zero. That from $C$ is $-1$ if $l<x<u$ and $y<c(x)$, otherwise zero. The contribution from $A$ is zero if $y>d$ and otherwise equals
\[
 \mathbf 1_{\{v<x\}}-\mathbf 1_{\{a(\max(e,y))<x\}} .
\]
Only the part of $A$ above height $y$ contributes, and its horizontal crossings telescope. The calculation is immediate for polygonal graphs. Uniform polygonal approximation with fixed endpoints, with interior nodes off the ray's line, gives the same formula for continuous graphs. Close approximations preserve both winding number and the strict inequalities in the formula.

The crossing count is at most one. A positive term from $B$ requires
$x<v$ and one from $A$ requires $x>v$. Two interior preimages would yield disjoint inverse neighborhoods and hence nearby points, outside the excluded graphs and lines, with at least two preimages. Thus $F$ maps the interior homeomorphically onto an open set $\Omega$. Moreover, no boundary value lies in $\Omega$. Otherwise, approach its boundary preimage from the interior and apply the continuous inverse on $\Omega$, a contradiction.

The same count imposes all three restrictions
\[
 \begin{array}{rll}
 x<a(y)&\text{for}& e<y<d,\\
 y<b(x)&\text{for}& l<x<v,\\
 y>c(x)&\text{for}& l<x<u
 \end{array}
 \quad\text{on }\Omega.
\]
To the right of $A$ one unit is subtracted from an upper bound of one. Above $B$ there is no positive term. Below $C$ its contribution cancels the upper bound of one. Openness of $\Omega$ and avoidance of $\Gamma$ extend the restrictions from generic points to all points in the indicated strips.

Consider now a point in the relative interior of an arc, with image
$P$. Cut out a small closed half-disk in $D$ whose flat edge lies on
that arc. Its semicircle misses $P$ under $F$. Indeed its endpoints
have different images from $P$ by strict monotonicity, and its open
part maps into $\Omega$.

Flatten the graph of the chosen arc in a small rectangle about $P$
disjoint from the image of the semicircle. The degree on the half-disk
is constant on each open half of the rectangle. The strip restriction
for this arc excludes one half from $\Omega$. The other has degree one,
as we see by approaching the chosen source point from the interior.
Thus every nearby point of $\Omega$ has its unique preimage in the
half-disk. If a second boundary point mapped to $P$, we could choose
the half-disk to miss it and approach it from the interior. This also
excludes coincidences between an arc interior and a vertex. The three
vertices have distinct images since each pair bounds a strictly monotone arc.
\end{proof}

\subsection{The disk of triangle shapes}

An affine image of a fixed unit equilateral triangle is determined, up
to similarity and reflection with fixed vertex labels, by the Gram
matrix of the linear map, modulo positive scalars. Normalize its inverse
to trace two. Positive definiteness then identifies labeled shapes with
the open unit disk in the two traceless coordinates. Vertex permutations
act by a dihedral group, so unlabeled shapes form a sector of angle
$\pi/3$. Use polar coordinates $(\rho,\vartheta)$, with $\vartheta$
increasing from the tall isosceles side to the broad isosceles side.
The positive boundary order for $d\rho\wedge d\vartheta$ goes outward
along the tall side and returns along the broad side.

Put $\psi=\pi/3-\vartheta$, $x=\rho\cos\psi$ and
$y=\rho\sin\psi$. The normalized inverse Gram matrix is
$\left(\begin{smallmatrix}1-x&-y\\-y&1+x\end{smallmatrix}\right)$,
so the Gram matrix is proportional to
$\left(\begin{smallmatrix}1+x&y\\y&1-x\end{smallmatrix}\right)$.
Normalize the longest side to have endpoints $(0,0),(1,0)$ and write the
third vertex as $(a,h)$, where $a+b=1$ and $b\le a$. Taking the inner product of the reference edges $(1,0)$ and
$(1/2,\sqrt3/2)$ in this metric and computing the area give
\begin{equation}\label{eq:coordinates}
 \begin{gathered}
 h=\frac{\sqrt3}{2}\frac{\sqrt{1-\rho^2}}{1+x},\qquad
 b=\frac12-\frac{\sqrt3}{2}\frac{y}{1+x},\\
 \det\frac{\partial(h,b)}{\partial(\rho,\vartheta)}
 =-\frac{3\rho}{4\sqrt{1-\rho^2}(1+x)^2}.
 \end{gathered}
\end{equation}
The inequalities $0\le y\le\sqrt3 x$ encode the choice of longest side and its ordering.

As $\rho\to1$, the height $h$ tends uniformly to zero. For $0<\epsilon<1$, the triangle contains the rectangle with horizontal interval $[a(1-\epsilon),a+b\epsilon]$ and height $h(1-\epsilon)$. Its first three horizontal sine modes, multiplied by its first vertical sine, give an upper bound for $\lambda_3$. Vertical Poincar\'e gives $\lambda_1\ge\pi^2/h^2$. Consequently
\[
 1\le R\le S\le (1-\epsilon)^{-2}+9h^2/\epsilon^2 .
\]
Taking $\epsilon=\sqrt h$ shows that $F\to(1,1)$ uniformly at the
outer arc. Collapse this arc to one point. The resulting compactification
is a closed topological disk. Its two distinguished boundary points are
the equilateral shape, with $F=(7/3,7/3)$, and the collapsed shape, with
$F=(1,1)$. The equilateral values are derived below. Continuity at every
nondegenerate shape follows from affine min--max comparison for ordered
eigenvalues.

\subsection{Second-level parity on the isosceles walls}

To choose the coordinate on each isosceles arc we first determine
the parity of the second mode. Write
\[
T_a=\{(x,z):|x|<az,\ 0<z<1\},\qquad a>0.
\]
On its right half, let $E_1<E_2\le E_3\le\cdots$ be the mixed levels,
Neumann on the median and Dirichlet elsewhere, and let $O$ be the first
all-Dirichlet level.

We recall Lam\'e's formula for the equilateral spectrum \cite{McC} to fix the parity
convention. For the unit equilateral
triangle based at the origin with adjacent side vectors $e_1,e_2$ at
$60^\circ$, odd reflection across each side tiles the plane with signed
copies. The reflecting lines through the origin generate the six-element
dihedral group. The opposite-edge reflection, followed by its parallel
reflection through the origin, gives translation by $\pm(e_1+e_2)$, and
its conjugates generate the period lattice with basis $e_1+e_2,-e_1+2e_2$.
Indeed the parallelogram contains six triangles. Odd extension identifies
the Dirichlet space with functions on this torus alternating under the
dihedral group, up to a constant norm factor. The zero boundary traces make this extension valid in $H^1$.

For a Fourier vector $\xi$ in cycles per unit length put
$m=\xi\cdot(e_1+e_2)$ and $q=\xi\cdot(-e_1+2e_2)$. Alternation kills
vectors on the mirrors. Every other orbit gives one alternating sum,
represented in the open $60^\circ$ sector by $p=m-q>0$ and $q>0$.
Directly, $4\pi^2|\xi|^2=(16\pi^2/9)(p^2+pq+q^2)$. The median reflection
exchanges $p,q$. The first four levels are therefore $3,7,7,12$ in these units, and the
second eigenspace has one even and one odd dimension under median reflection.

\begin{lemma}[Boundary incidences]\label{lem:rays}
Every real second Dirichlet eigenfunction of a triangle has two nodal
domains and at most two interior nodal rays ending on the boundary,
counted with multiplicity. At a regular edge a normal derivative zero of
order $m$ counts $m$ times. At a corner the $k$th leading angular mode
counts $k-1$ times.
\end{lemma}
\begin{proof}
Every nonzero real eigenfunction at a full second Dirichlet eigenvalue has
exactly two nodal domains. Indeed it changes sign by orthogonality to the
positive ground state. If it had at least three nodal domains, a nonzero linear
combination of its restrictions to two of them could be made orthogonal
to the ground. Its Rayleigh quotient would equal the second eigenvalue,
so it would be an actual second eigenfunction, yet vanish on the third
open nodal domain, contradicting unique continuation. Nodal restrictions
are admissible by the usual $H^1_0$ truncation argument. This proof applies
to every vector of a possibly multiple eigenspace.

For a Dirichlet eigenfunction on a triangle, let $B$ count the interior
nodal rays ending on the boundary, with local multiplicity. Adjoin the
boundary cycle to its finite nodal graph. If $C$ is the number of
components of this enlarged graph and $d_v$ the degrees of its interior
vertices, planar Euler counting gives
\begin{equation}\label{eq:parity-nodal-budget}
\#\{\text{nodal domains}\}
=C+\frac B2+\sum_{v\,\text{interior}}(d_v/2-1).
\end{equation}
Here $C\ge1$ and every interior degree is even and at least four, apart
from degree-two subdivision vertices.

At an open edge a normal-trace zero
of order $m$ gives $m$ interior rays, by odd reflection. At a corner of
angle $\omega$, the first nonzero term of the separated expansion
\[
\sum_{k\ge1}c_kJ_{k\pi/\omega}(\sqrt\lambda r)
                 \sin(k\pi\theta/\omega)
\]
gives $k-1$ rays. The regular expansion converges
on a smaller wedge, uniformly after factoring out the leading radial power and using angular or logarithmic radial derivatives. Indeed separation at a small circle gives radial quotients decaying geometrically in the angular index at half the radius, even after polynomial derivative losses. The leading term also excludes accumulation
of boundary zeros or interior branching near a corner. Together with
the analytic interior and edge expansions this justifies the finite graph.
Thus a second eigenfunction with two distinct boundary incidences has
exactly those two, each of multiplicity one, and no other boundary
incidence, including a tangency or a vertex ray.
\end{proof}

\begin{lemma}\label{lem:isosceles-parity}
We have $E_2<O$ for $a<1/\sqrt3$ and $O<E_2$ for $a>1/\sqrt3$.
At an equality, the mixed $E_2$ eigenspace is one-dimensional and
\[
\frac{d}{d\log a}\log\frac{O}{E_2}<0.
\]
\end{lemma}

\begin{proof}
Now suppose $E_2=O=\lambda$. Evenly reflect any nonzero mixed $E_2$ mode
$\eta$, and oddly reflect the positive Dirichlet ground $\psi$ from the
right half. The ground $E_1$ is the only full level below $\lambda$, so
these are full second eigenfunctions even if the mixed level initially
has multiplicity. Polarized translation Rellich in the horizontal
direction gives
\[
\int_{\partial T_a}n_x\eta_n\psi_n\,ds=0,
\qquad
\int_{\text{right slant}}\eta_n\psi_n\,ds=0.
\]
By parity the slant contributions are equal and the base contributes
zero, giving the second identity. Since $\psi_n$
has fixed nonzero sign and $\eta_n$ cannot vanish identically on an edge,
$\eta_n$ changes sign on the right slant and, by reflection, on the left.
This accounts for all boundary incidences by~\eqref{eq:parity-nodal-budget}.
There is exactly one simple transition on each slant, no normal-trace
zero on the open base, and a nonzero first corner coefficient at every
vertex. In particular the leading apex coefficient is nonzero for every
nonzero vector in the mixed $E_2$ eigenspace. This coefficient is a linear
functional, so that eigenspace is one-dimensional.

Normalize both half-domain modes to norm one. Traverse the right outer
boundary from the apex down the slant to the outer base corner, then
along the base to its midpoint, and put $H=\eta_n/\psi_n$. Let
$\kappa=\pi/(2\arctan a)$. At the apex the leading even exponent of
$\eta$ is $\kappa$, while that of the positive half-Dirichlet ground
is $2\kappa$. Choose the sign of $\eta$ so that $H\to-\infty$ there.
After its unique slant transition $H$ is positive. At the outer corner
both first angular coefficients are nonzero and have the same exponent.
The outward normal derivatives of the first angular term have the same
sign on both incident sides. Hence $H$ extends continuously through this
corner with a finite value $q>0$. At the base midpoint $\eta_n\ne0$,
whereas the positive half-Dirichlet ground has a nonzero right-angle
term proportional to $x(1-z)$. Thus $H\to+\infty$ at the midpoint.

The function $H$ is nondecreasing throughout this traversal. Otherwise
choose $c$ strictly between two values displaying a decrease, avoiding
the corner value $q$. The limits $-\infty$ and $+\infty$ force three
disjoint sign transitions of $H-c$ on open boundary intervals. They are
three boundary incidences of the nonzero second eigenfunction
$\eta-c\psi$, contradicting~\eqref{eq:parity-nodal-budget}. In fact the
order is strict. Equality at two distinct points would make $H$ constant
on an open edge interval, and unique continuation from zero Cauchy data
would give $\eta=c\psi$, contrary to parity.

Dilation Rellich about the apex gives equal half-base flux masses
\[
\int_{\text{half-base}}\eta_n^2\,ds
=\int_{\text{half-base}}\psi_n^2\,ds=2\lambda.
\]
Since $H\ge q>0$ there and tends to infinity, this forces $q<1$.
Dilation about the opposite base vertex similarly gives equal slant
masses
\[
\int_{\text{slant}}\eta_n^2\,ds
=\int_{\text{slant}}\psi_n^2\,ds
=\frac{2\lambda\sqrt{1+a^2}}a.
\]
On the slant, $H$ increases from $-\infty$ to $q\in(0,1)$.
Consequently $\eta_n^2-\psi_n^2$ changes sign once, from positive to
negative. If $z_0$ is that transition height, equal masses yield
\[
\int_{\text{slant}}z(\eta_n^2-\psi_n^2)\,ds
=\int_{\text{slant}}(z-z_0)(\eta_n^2-\psi_n^2)\,ds<0.
\]
Thus their normalized pressure means satisfy
$\mathbb E_\eta[z]<\mathbb E_\psi[z]$.

All these Rellich identities hold by corner excision. A triangle corner
has first exponent $\pi/\omega>1$, so the excised boundary terms for
bounded affine vector fields are $O(\epsilon^{2\pi/\omega-1})$ and
vanish. Polarization has the same estimate. The mixed $E_2$ branch is
simple at the equality, as proved above, and hence analytic in the
fixed-domain form family obtained by $x=aX$. The Dirichlet ground is
always simple. Logarithmic horizontal dilation has slant normal velocity
$az/\sqrt{1+a^2}$ and zero normal velocity on the other sides. Hadamard
therefore gives
\[
\frac{d}{d\log a}\log\frac{O}{E_2}
=-2\bigl(\mathbb E_\psi[z]-\mathbb E_\eta[z]\bigr)<0.
\]

Finally $\log(O/E_2)$ is continuous for $a>0$ and every zero is a strict
downward crossing. Two zeros would give consecutive zeros by compactness and isolation, with incompatible signs between them. The explicit equilateral spectrum has levels proportional to
$3,7,7,12$, with one even and one odd member of the second doublet, so
$a=1/\sqrt3$ is a zero. This proves both asserted signs.
\end{proof}

\subsection{Which coordinate to use on the isosceles walls}

Put $\nu=\pi/(2\arctan a)$ and $N=E_1$. Thus $\nu=3$ is
equilateral, $\nu>3$ describes the tall family, and $1<\nu<3$ the
broad family. Lemma~\ref{lem:isosceles-parity} supplies the second-level
parity comparison. Endo and Liu \cite{EL1,EL2} prove the more general simplicity
theorem for the second level of every nonequilateral triangle.

We shall prove three boundary orders.
\begin{enumerate}
\item On the tall wall from $\nu=3$ to $\nu=6$, $S=O/N$ strictly increases.
\item On the rest of the tall wall, $R=E_2/N$ strictly decreases.
\item On the broad wall in return order, $\nu$ goes from $1$ to $3$ and $R=O/N$ strictly increases.
\end{enumerate}
These are the three arcs in Lemma~\ref{lem:arcs}. Once their orders
are proved, it remains to establish positive local orientation in the
scalene interior. We change coordinates at $\nu=6$ because the estimates overlap
there. The third level can change parity farther along the second arc.

\subsection{An integral order for the two ground states}\label{sec:order}

\begin{proposition}\label{prop:odd}
The quotient $O/N$ is strictly increasing in $\nu$ on $1<\nu<\infty$.
\end{proposition}
\begin{proof}

On $\Omega=\{0<x<az,\ 0<z<1\}$ let $\phi,\psi$ be positive normalized ground states with Neumann and Dirichlet conditions, respectively, at $x=0$. The other conditions are Dirichlet. We prove that $\psi/\phi$ is nondecreasing in both coordinates.

Call a nonnegative function of two variables \emph{ordered} if all its $2\times2$ minors with increasing arguments are nonnegative. The indicator of $\Omega$ is ordered since the region is closed under coordinatewise minima and maxima. Let $G_h(t)=(4\pi h)^{-1/2}\exp(-t^2/(4h))$. On the half-plane $x>0$ use the two kernels
\[
 K_N(x,u)=G_h(x-u)+G_h(x+u),\qquad
 K_D(x,u)=G_h(x-u)-G_h(x+u).
\]
A step consists of this integration in $x$, ordinary Gaussian integration in $z$, then multiplication by $\mathbf1_\Omega$ after \emph{both} integrations. These steps are the even and odd restrictions of full-plane Gaussian convolution of the zero extension from $T_a$, followed by restriction to $T_a$.

Both $G_h(z-v)$ and $K_N$ are ordered. For $K_N$ the two-variable factor is $\cosh(xu/(2h))$, whose logarithm has nonnegative mixed derivative. Moreover $K_D/K_N=\tanh(xu/(2h))$ increases in both arguments.

Iterate from $F_N=F_D=\mathbf1_\Omega$. At each step $F_N$ is ordered and $F_D/F_N$ is nondecreasing in each coordinate on their common positive support. Indeed composition of ordered kernels preserves the minors by expanding each determinant and pairing the two orders of the integration variables. Pointwise products also preserve order. After integration in $x$ the new ratio is the average of
\[
 \tanh(xu/(2h))\, (F_D/F_N)(u,z)
\]
with weights proportional to $K_N(x,u)F_N(u,z)$. Increasing either $x$ or $z$ shifts these weights toward larger $u$ while increasing the integrand. Explicitly, old and new weights $w,w'$ satisfy $w(u)w'(v)\ge w(v)w'(u)$ for $u<v$, giving the expectation comparison by pairing terms. When $z$ increases, the interval $0<u<az$ gains support only at its upper end, so the same comparison holds.

After this step the common support is rectangular. The $z$ step uses the same argument with no hyperbolic tangent. Cutting back preserves both properties.

The two compact symmetric operators have strictly positive kernels inside $\Omega$ and nonnegative spectrum by the full-plane Fourier multiplier. For fixed $h$, normalized iteration converges to the positive normalized principal eigenfunctions. Indeed taking the absolute value strictly improves the quadratic form of any sign-changing maximizer, giving simplicity and nonzero overlap with the initial data.

As $h\downarrow0$ these eigenfunctions converge to $\phi,\psi$ in $L^2$. Their full-triangle extensions, scaled to norm one, minimize in their respective parity classes the forms
\[
 \int_{\mathbb R^2}\frac{1-e^{-h|\xi|^2}}{h}\,|\widehat u(\xi)|^2\,d\xi
\]
on unit vectors supported in the closed triangle, for unitary Fourier transform with phase $-x\cdot\xi$. Testing on the Dirichlet minimizers bounds these energies. For $|\xi|>M$ the weight is at least $M^2/2$ once $h M^2\le1$. The uniform tail estimate along each sequence tending to zero and bounded spatial support give precompactness in $L^2$. Restriction to each frequency ball gives the limiting Dirichlet lower bound. An $H^1$ function supported in the closed triangle has zero trace there. Uniqueness of each positive half-domain ground state now identifies the limit.

Both limit passages preserve the coordinate comparisons by almost-everywhere subsequences, Fubini and continuity inside.

On the slant $x=az$ approach along $(az-\epsilon,z)$ to see that $\psi_n/\phi_n$ is nondecreasing in $z$, with subscripts denoting outward normal derivatives. It is positive by the boundary point lemma and tends to zero at the apex. Indeed the first angular exponents are $2\nu$ and $\nu$ respectively, with nonzero coefficients by projection onto the positive first angular mode.

Rellich dilation about the opposite base vertex after reflection gives $\int_{\rm slant}u_n^2/\lambda=2\sqrt{1+a^2}/a$ for either half-normalized state. Under log-$a$ variation the normal velocity on the slant is $az/\sqrt{1+a^2}$, so
\[
 \frac{d\log\lambda}{d\log a}=-2\,\mathbb E_{u_n^2}[z],
\]
where the weights are normalized slant flux. The increasing nonconstant squared normal ratio makes this mean strictly larger for $\psi$ than for $\phi$, by strict covariance. Thus $O/N$ strictly decreases in $a$, or equivalently strictly increases in $\nu$.

\end{proof}

\subsection{The switch between boundary coordinates}

We first show that $\lambda_3=O$ on the first arc. In view of
Lemma~\ref{lem:isosceles-parity}, it suffices to prove $E_3>O$ for
$3\le\nu\le6$. Write
\[
 b=j_{\nu,3},\qquad o=j_{2\nu,1},\qquad
 \delta=\frac{\pi}{2\nu},\quad c=\cos\delta,\quad L=\log\sec\delta.
\]
The normalized Bessel series from Section~\ref{sec:tall}, bounded by
consecutive partial sums through terms $32$ and $33$, gives
\[
\begin{array}{c|ccc}
 \nu &4&5&6\\\hline
 b>&14.3&15.69&16.95\\
 o<&12.3&14.48&16.7
\end{array}
\]
In the first row $J_\nu$ is positive at the indicated point, which lies below $\nu+7\pi/2<j_{\nu,4}$ by \eqref{eq:zero}. In the second row $J_{2\nu}$ is negative. These imply the inequalities by simplicity and sign at zero.

While $b\ge o$, the ratio $b/o$ is strictly decreasing in $\nu$. The logarithmic derivatives with respect to $\log\nu$ are respectively
\[
 2\int_0^\infty e^{-2s}K_0(2b\sinh(s/\nu))\,ds,\qquad
 2\int_0^\infty e^{-2s}K_0(2o\sinh(s/(2\nu)))\,ds .
\]
The first integrand is smaller because $K_0$ is strictly decreasing. Since $b/o>1$ at $\nu=6$, continuation gives $b/o>1$ and strict decrease throughout $[3,6]$.

We must also exclude higher even angular frequencies below $O$ on the larger comparison sector. Indeed $O\le o^2\le P(\nu)$ by the same odd trial as in \eqref{eq:odd}. The quotient $o^2/\nu^2$ decreases by radial min--max, since division by $\nu^2$ decreases
the weight of the radial derivative. At $3$ it is at most $P(3)/9<15$. Thus
\[
 j_{3\nu,1}^2\ge o^2+5\nu^2>o^2/c^2
\]
by the angular potential difference on the unit sector and $\tan^2\delta\le1/3$. If $E_3\le O$, comparison consequently gives $cb\le\sqrt{E_3}\le o$. On $[3,4]$ and $[4,5]$ this contradicts the left-endpoint cosine and right-endpoint ratio bounds, since
\[
 .866\cdot14.3>12.3,\qquad .9238\cdot15.69>14.48 .
\]

On $[5,6]$ suppose $K^2=E_3\le O$. We have $K^2\le o^2<9\nu^2$ by the decrease of $o^2/\nu^2$ and $P(5)<9\cdot25$. Also $\nu L<.26$ and $e^{2L}<1.11$ by evaluating at $5$. Only the radial extension comparison is needed here. In \eqref{eq:cap} we still have $D\ge0$, and $K^2M_c<Z/3$ since $4K^2e^{2L}L^2/\pi^2<1/3$. Thus, with the notation and sign choice used in the radial comparison, $w(0)/p\le3\overline L/2<L/5$. The sector comparison gives $b\le o/c<3\sqrt{1.11}\,\nu<3.2\nu$. Thus $b-K\le bL<.832<\pi/2$, so the index is still $3$ and $K>\nu$. By concavity $\log(b/K)<L/5$. This is impossible since
\[
 b/o>16.95/16.7>\exp(.052/5)\ge\exp(L/5).
\]
Hence the third level on the first arc is $O$. Proposition~\ref{prop:odd} proves both the first and third boundary orders.

Finally $j_{\nu,2}/\nu$ is nonincreasing by radial min--max. The same series gives $J_6(14.4)>0$, while $j_{6,1}^2\le P(3)<14.4^2$. Hence $j_{\nu,2}<12\nu/5$ on $\nu\ge6$. The ratio comparison after \eqref{eq:lowerband} uses only this bound on the second zero and $E_2\le O$, both now available. It gives $(E_2/N)'<0$, the second boundary order.
The three endpoints of Lemma~\ref{lem:arcs} now have images
\[
 U=(7/3,7/3),\qquad V=(R(6),S(6)),\qquad L=(1,1).
\]
In particular $S(6)>7/3$ and $R(6)>1$. The arcs run from $U$ to $V$,
from $V$ to $L$ and from $L$ to $U$, in that order. Only the interior
orientation remains to be proved.

\section{Local orientation of the first three eigenvalues}\label{sec:local}

It remains to show that the ratio map preserves orientation at each
scalene triangle. The preceding boundary argument requires no derivative
on either isosceles family in the direction transverse to the family.

\begin{proposition}\label{prop:orientation}
At every scalene triangle $\lambda_1<\lambda_2<\lambda_3<\lambda_4$ and
\[
                 J=\det D_{(\rho,\vartheta)}(\log R,\log S)>0.
\]
\end{proposition}

The proof is computer-assisted. We describe the estimates used to isolate
the eigenvalues and control their derivatives, then verify that their
regions cover the open sector. The regional proofs and arithmetic checks
in the supplement form part of the proof. The \href{https://github.com/michaeliu4/triangle-dirichlet-eigenvalues/blob/e6bc8455f58386bd0c0971dc804a2531bb70529f/GUIDE.md}{\texttt{GUIDE.md}}
file pairs the proofs with the programs. Section~\ref{sec:guide}
lists the signs and coordinates and explains how to run the checks.

\subsection{What the local determinant measures}

Normalize a simple mode $u_i$ to unit mass and put $K_i=\lambda_i^{-1}\int\nabla u_i\otimes\nabla u_i$. On an edge of length $l$ the measure $(\partial_nu_i)^2/\lambda_i$ has total mass $l/\mathcal A$, where $\mathcal A$ is the area, by Rellich dilation about the opposite vertex \cite[Theorem~1]{Christianson}. Mark the barycenter of this measure on each edge.

The three lines perpendicular to the edges through these marks meet at a point $C_i$. Indeed, translation and rotation invariance give zero total force
and torque for the edge pressures. The resultant on each edge acts
at its mark and has magnitude $l/\mathcal A$. Taking moments about the intersection of any two gives the assertion.

An infinitesimal linear deformation $x\mapsto x+tMx$ gives $-2\operatorname{tr}(M K_i)$ for the derivative of $\log\lambda_i$. Comparing this with the boundary integral, using that each mark is the projection of $C_i$, yields
\[
 K_i=\sum_e\frac{l_e(b_e-n_e\cdot C_i)}{2\mathcal A}\,n_e\otimes n_e ,
 \qquad n_e\cdot x=b_e\quad\text{on edge }e .
\]
The coefficients are the signed barycentric coordinates of $C_i$. The three normal projections $n_e\otimes n_e$ are distinct points of a circle in the trace-one plane, hence affinely independent. Consequently the map $C_i\mapsto K_i$ is an affine isomorphism.
Trace-free symmetric matrices describe the two infinitesimal changes
of shape modulo rotation and scale. Pairing them with $K_2-K_1$ and
$K_3-K_1$ shows that $J=0$ precisely when $C_1,C_2,C_3$ are collinear.
We shall estimate the derivatives directly.

\subsection{From trial functions to eigenvalue derivatives}

We give the transfer argument in its simplest form. Let $a$ and
$m$ be the energy and mass forms on a fixed domain. A dot denotes
differentiation in one chart coordinate. Write $\|w\|_a^2=a[w]$ and
$\|B\|_a$ for the form norm of $B$ relative to $a$.

\begin{lemma}[Residual and derivative bounds]\label{lem:transfer}
Let $u_l$ be an $m$-orthonormal eigenbasis. For a trial pair $(z,v)$
with $m[v]=1$, set $r=a(v,\cdot)-z m(v,\cdot)$ and
$\epsilon=\|r\|_{a^*}$. For a finite block $I$ separated from the
remaining levels at $z$, let $P_I$ be its spectral projection. Then
\[
 \|(1-P_I)v\|_a
 \le \epsilon\sup_{l\notin I}\frac{\lambda_l}{|\lambda_l-z|}.
\]
For a simple level $\lambda$ with normalized eigenfunction $u$,
if $\|v-u\|_a\le\eta$, then
\[
 \left|\frac{\dot\lambda}{\lambda}
    -\left(\frac{\dot a[v]}{\lambda}-\dot m[v]\right)\right|
 \le\left(\frac{\|\dot a\|_a}{\lambda}+\|\dot m\|_a\right)
       \eta(\sqrt\lambda+\|v\|_a).
\]
\end{lemma}
\begin{proof}
The identity
$\epsilon^2=\sum_l(\lambda_l-z)^2 |m(v,u_l)|^2/\lambda_l$
gives the first bound. Differentiate the eigenvalue equation to get
$\dot\lambda=\dot a[u]-\lambda\dot m[u]$, then use
$B[u]-B[v]=B(u-v,u+v)$ for each differentiated form.
\end{proof}

For a single level choose $u=P_Iv/\|P_Iv\|_m$ when $P_Iv\ne0$.
The energy error is then bounded by the first estimate plus
$\sqrt\lambda(1-\|P_Iv\|_m)$. This explains the two distinct tasks
in a regional calculation. First, an independent lower bound on the
next level and disjoint residual intervals identify the indices.
Second, the derivative errors must be smaller than the margin in
the determinant. The regional proofs sharpen these bounds
when necessary by pairing the residual with the trial vector or by
differentiating the equation on the orthogonal complement.
The denominator in the lemma is the true eigenvalue, so the
enclosure of that level must also be used when estimating its
reciprocal. All these estimates include the modes omitted from the
trial space.

In a narrow triangle we can also cut across the triangle near the
shorter end and prescribe the first sine coefficient of the trace. At a given trial energy, minimizing over the other modes gives a scalar boundary response. A coercive bound on the space of variations with zero first trace is needed \emph{before} eliminating the higher modes. This proves simplicity once we show that the first coefficient
cannot vanish. Indeed a mode with vanishing first trace would vanish in the eliminated part by coercivity, after which the remaining scalar channel has zero value and flux at the cut. This argument still applies at a pole of the separated scalar Dirichlet problem.

The sign in these charts is easiest to see from a three-point
determinant. For any coordinates $(p,q)$ put $W_i=c\lambda_i$ with
the same positive shape factor $c$ for each $i$. Subtracting the first
row from the other two gives
\begin{equation}\label{eq:samples}
 \det D_{p,q}(\log R,\log S)
 =\det\big(1,\partial_p\log W_i,\partial_q\log W_i\big)_{i=1}^3 .
\end{equation}
Thus common translations of the last two columns have no effect.
Section~\ref{sec:outer} applies this identity to the scalar response
at a cut.

\subsection{The inner disk}

At the equilateral point the second and third levels coincide.
To avoid differentiating them separately, set
\[
 c=\cos(3\vartheta),\qquad M=\tfrac32(R+S),\qquad
 D=\frac{9(S-R)^2}{4\gamma^2},\qquad \gamma=\frac{59049}{3200\pi^2}.
\]
In the units of Section~\ref{sec:geometry}, the spectral subspaces at
energies $3,7$ are continued as graphs over the equilateral eigenspaces.
For $0<\rho\le .30$ the corrections to the two energies are bounded
by $.071$ and $.75$, respectively. The comparison with $1-\rho$
times the equilateral form gives $\lambda_2\ge .70\cdot7$ and
$\lambda_4\ge .70\cdot12$, so the graphs capture the intended levels.
Checks 1--2 and the inner disk proof in the supplement give $D>0$ and
\[
 \frac{M_\rho}{\rho}<.023,\quad \frac{M_c}{\rho^3}>.032,\quad
 \frac{D_\rho}{\rho}>1.738,\quad 0<\frac{D_c}{\rho^3}<.206 .
\]
Hence
\[
 \rho^{-4}\det D_{\rho,c}(M,D)
 <.023\cdot.206-.032\cdot1.738<-.050 .
\]
Since $c$ decreases with $\vartheta$ and the change from $(R,S)$ to
$(M,D)$ has positive determinant for $S>R$, we get $J>0$.

The power $\rho^4$ in this comparison comes from symmetry.
The truncations retain complete equilateral eigenspaces. Consequently homogeneous terms of the graph
recursion are equivariant under the three vertex reflections, by induction. Scalar traces, squared norms and trace
products used in the bounds are invariant. This also holds for the
squared norm of an angular derivative, as the reflection sign cancels.
In polar coordinates a homogeneous term of degree $j$ has frequencies
at most $j$, of the same parity. Invariance leaves only cosines of
multiples of three. In particular the linear invariant is zero, and
the quadratic invariant is independent of angle. The scalar quantities
with the constant subtracted can thus be divided by $\rho^2$, and their
$c$ derivatives by $\rho^3$, where $c=\cos(3\vartheta)$. This argument
applies to the exact coefficients before enclosure. The interval check
in the supplement compares 78 required norm components and nine normalized
scalar intervals to their upper bounds or stated ranges.

For clarity we give the rounding step for $b_+$ in \S2 of the angular
addendum. Put $z=\rho/.30$. In units of $10^{-9}$ let $A_j,Z_j$ be the
first three entries ($j=0,1,2$) in the rows \texttt{trem} and
\texttt{z}, respectively. The omitted and retained components lie in
orthogonal subspaces even after $j$ angular derivatives. They carry
factors $z^2$ and $z^{10}$, respectively. For $z\le5/8$, after removing
$z^2$, bound their combined norm in these units by
$\sqrt{A_j^2+(5/8)^{16}Z_j^2}$. Rounding up gives
\[
 \begin{array}{c|rrr}
 E & j=0& j=1&j=2\\ \hline
 7&16987170&20127300&41688119\\
 3&4515342&5523308&11236646
 \end{array}
\]
which implies both rows of $b_+$ before any coarser rounding.

Measure the angle $\theta$ from the relevant wall and use $r=\rho\cos\theta$, $w=3\tan^2\theta$. The Jacobian has positive sign in the tall chart and negative sign in the broad chart in $(r,w)$, since the broad angle decreases with $\vartheta$. Start with $.25\le r\le.50$, $0\le w\le1$ at each wall. There is overlap with the disk since $.25\sqrt{4/3}<.30$. For the next charts split at $w_{\rm tall}=2/3$. The tall intervals, at $0\le w\le 2/3$, are
\[
 [.50,.70],\quad [.70,.78-.09w],\quad [.78-.12w,.88-.12w],
\]
\[
 [.88-.132w,.93-.132w],\qquad [.93-.132w,.962-.132w] .
\]
Each starts no higher than the previous endpoint. The final polar radius is at least $.962$ since $(.962-.132w)^2(1+w/3)-.962^2\ge w(.054-.068w)$. The final chart uses a separate fourth-level barrier.

The first of these intervals needs special care. On the tall wall
levels three and four may exchange order. Check~5 isolates their
joint subspace and estimates
\[
 T=(\lambda_3+\lambda_4)/2,\qquad d=(\lambda_4-\lambda_3)^2/4 .
\]
Let $z=r^2w/3$ and
$\mathcal D=(\log R)_r\partial_z-(\log R)_z\partial_r$ in $(r,z)$.
Using the radial derivative at fixed $w$ in both terms gives the
same operator, since the extra $\partial_z$ terms cancel.
This derivative runs along a level curve of $R$. The bounds are
\[
 -\lambda_1^2\mathcal D(d/\lambda_1^2)>.95,\qquad
 |\lambda_1\mathcal D(T/\lambda_1)|<.32,\qquad d<.641 .
\]
At positive shear the isolated cluster persists in a neighborhood,
even at a chart edge. A zero of the nonnegative analytic function $d$
there would have zero gradient, contrary to the first bound. Therefore
$\lambda_1\mathcal D S>-.32+.95/(2\sqrt{.641})>0$ there.
The argument uses no transverse derivative of the ordered third
level at the wall crossing.

On the broad side the split has $1.44<w_{\rm broad}<1.45$. The broad continuation reaches $r=.66$ for $w\le1$. For $w>1$ in this region, $r_{\rm broad}/r_{\rm tall}=(1+\sqrt{w_{\rm tall}})/2$ so the first tall sector reaches beyond $r_{\rm broad}=.45$. The intervening chart covers $[.45,.66]$ since $.57<\tan\theta<.71$ there. For $w\le1.2$ one further chart covers $[.66-.10w,.78-.10w]$. Put $f(w)=1-.16w+.027w^2$. The last three broad charts cover
\[
 r/f(w)\in[.77,.89],\quad [.89,.93],\quad [.93,.962],
 \qquad 0\le w\le1.47 .
\]
Separate lower bounds on the fourth level keep the third level isolated. The overlap follows from $.78-.10w>.77f(w)$ for $w\le1.2$ and $.77f(w)<.66$ above $1.2$. Finally $f(w)\sqrt{1+w/3}\ge1$, since for $0<w\le1.47$ the difference of the squared sides times $3\cdot10^6/w$ is at least $44000w^2-81200w+40000>0$.

Here is the finite comparison used in the Jacobi bounds of checks~10
and~19. On the reference triangle write $t_v$ for the barycentric
coordinate at vertex $v$ and set
\[
 B(x)=\sum_v t_v(x)vv^T-xx^T .
\]
This covariance matrix annihilates the normal on each edge. Hence
$-\operatorname{div}(B\nabla)$ is symmetric on polynomials. It preserves
degree and acts on the top homogeneous part of degree $n$ by $n(n+2)$,
as follows by differentiating $xx^T\nabla$. By symmetry it thus acts
by that scalar on the entire orthogonal layer of degree $n$.

Write the constant energy matrix as $\beta B+N$ with $\beta>0$ and
$N$ positive definite. Let $P_n$ denote the $L^2$ projection onto the
degree-$n$ layer, and $P_{\le K}=\sum_{n\le K}P_n$. For $u\in H^1_0$,
Bessel's inequality for the gradients of orthonormal polynomials in
the $B$ inner product and polynomial density in $L^2$ give
\[
 \int\nabla u^TB\nabla u\ge
 \sum_{n\le K}n(n+2)\|P_nu\|^2+(K+1)(K+3)\|u-P_{\le K}u\|^2 .
\]
For the $N$ term project onto the gradients of the nonconstant basis
polynomials $E_j$ through degree $K$, with Gram matrix $Q$ in the $N$
inner product. The pairings are
$\langle u,-\operatorname{div}(N\nabla E_j)\rangle$ by the zero boundary
trace. These polynomials have degree at most $K$, so the pairings
are $Lx$ for the moment vector $x$ of $P_{\le K}u$. This adds
$x^TL^TQ^{-1}Lx$ to $\beta$ times the preceding lower bound and gives
the matrix and the tail estimate used in both checks.

\subsection{Outer charts}\label{sec:outer}

Suppose $\rho>.962$ and again use the longest-side coordinates of \eqref{eq:coordinates}. Then
\[
 1-\rho^2=\frac{3h^2}{(1-ab+h^2)^2}<.074556 .
\]
This expression is increasing in $h^2$ for $h^2\le1-a^2\le1-ab$. If $b\ge.25$, then $4h^2<.069$, since at $.069$ the expression would exceed $.07516$. The slab $.045\le4h^2\le.069$ overlaps the thin sector $(2h/\pi)^{2/3}\le1/6$, since $\pi^2/216>.045$.

For $.10\le b\le.25$ we similarly have $(4h^2)^{1/3}<.45$, since otherwise the expression would exceed $.07854$. The slab $.28\le(4h^2)^{1/3}\le.45$ overlaps the second thin sector $(2h/\pi)^{2/3}\le2/15$, since $(2/15)\pi^{2/3}>.28$.

Both slabs use the two arms of the triangle joined along the altitude. The parameter $(a-b)/\sqrt{ab}$ ranges from $2/\sqrt3$ to $8/3$ in the second slab. The positive signs in height and increasing skew give negative signs in $(h,b)$, hence the desired polar sign by \eqref{eq:coordinates}.

The lower Airy levels needed for the barriers follow from the same
phase as in Section~\ref{sec:airy}. The estimate $\phi(x)<x+.89$ is
proved in \S2 of the two-speed comparison in the supplement. For the tent with horizontal lengths $a,b$, let $p=2e_j^{3/2}/3$, where $e_j$ is the eigenvalue
of the tent operator. The matching condition
$\phi(pa)+\phi(pb)=j\pi$ gives $p>j\pi-1.78$. Thus
\[
               e_1>1.60,\quad e_2>3.57,\quad
               e_3>5.08,\quad e_4>6.39 .
\]
The first and last inequalities enter the spectral barriers for the arms.

For check~20, put $\omega=4h^2\in[.045,.069]$. Since $h<.132$,
the standalone fourth-level comparison (1) for check~21 gives
\[
 h^2\lambda_4>9.86(1+.945\omega^{1/3})^3>18+120\omega .
\]
For the last inequality the middle expression is concave in $\omega$
and exceeds $23.51$ and $26.34$ at the two endpoints, respectively.

For checks~22 and~23 we give the harmonic mean estimate used in the
lower comparison. Write $\tau=(2h/\pi)^{2/3}\le1/6$, $0\le E\le10$ and
\[
 I(x)=\frac32\int_0^1\frac{\sqrt u}{1+xu}\,du,\qquad
 L(E)=E I(\tau E)^{2/3}.
\]
Cauchy--Schwarz gives $II''\ge2(I')^2$, so $1/I$ is concave. For
$q=\sqrt{5/3}\in(1.29,1.291)$ we have $(q-1)/(q+1)>.1265$. Hence
$\arctan q>3.14/4+.1265-.1265^3/3>.9108$ by the addition formula,
and $I(5/3)=\tfrac95(1-\arctan(q)/q)<60/113$. The chord from
$1/I(0)=1$ gives $1/I(x)\ge1+.53x$ on $[0,5/3]$. Thus
\[
 L(E)\le E/(1+.53\tau E)^{2/3}.
\]
In the physical strip comparison we use only the lower estimates
for the first and fourth shifted levels. The three disjoint residual
intervals each contain spectrum and lie below the fourth-level bound
$D_4$ in the respective arm proofs. This identifies all three simple
levels without using upper bounds from the strip comparison.

For $b<.10$ put
\[
 \alpha=\arctan(h/a),\qquad k_t=\tan(\alpha/2),\qquad
 m=ab/h-h,\qquad s=\frac{m+k_t}{1-m k_t}.
\]
Let $\gamma$ be the angle at $(a,h)$ and $r_0=\sqrt{a^2+h^2}$.
Then $m=-\cot\gamma$ and $s=(1-r_0)/(k_t(1+r_0))$.
Thus $m=0$ marks a right angle and $s=0$ the tall isosceles wall. We have $k_t<.082$. Indeed, writing $h=a\tan\alpha$ and dividing the numerator and denominator of the shape identity by $a^2$ gives
\[
 1-\rho^2=\frac{3\tan^2\alpha}
 {(1/a-b+a\tan^2\alpha)^2}.
\]
If $k_t\ge.082$, substitute $\tan\alpha=2(.082)/(1-.082^2)$ as a lower test using the preceding height monotonicity. Since $1/a-b=1+b^2/a\le1+.01/.9$, this already contradicts $1-\rho^2<.074556$.

For the narrow caps with a sloping cut ($m\ge.35$), set $\chi=m\alpha$,
$\kappa=(2\pi^2m^2)^{-1/3}$ and
$W_i=\lambda_i\alpha^2(a^2+h^2)/\pi^2=1+2\kappa Q_i$.
Differentiating the trace equation as in the compact cap proof, \S4,
gives the two derivatives of $\log W_i$ in $(\log\alpha,\log m)$
as $2\kappa G(Q_i)$ and $2\chi\kappa F(Q_i)$. Here $G,F$ are the
two quotients in formula~(6) of that proof. The determinant
in \eqref{eq:samples} becomes
\[
 4\chi\kappa^2\det(1,G(Q_i),F(Q_i))_{i=1}^3 .
\]
Checks 28--30 give $G'>0$ and $G'F''-F'G''<0$ on the respective
energy intervals. Thus the three points in increasing order of energy
lie on a strictly concave graph, giving a negative sign. In the
centered cap, check~27 instead gives a strictly convex graph and
a negative factor in the last column, with the same conclusion.

We check the coverage, deferring two details of the spectral window
to Section~\ref{sec:joins}.
\begin{itemize}
\item For $m\le1$ and $k_t^{1/3}\ge.266$ use the three overlapping fixed-apex charts
\[
 \begin{array}{c|ccc}
 k_t^{1/3}&[.266,.301]&[.300,.334]&[.333,.435]\\
 \text{allowed }s^2\text{ up to}&1.14&1.20&1.60 .
 \end{array}
\]
Since $m\le1$ and $1-mk_t\ge1-k_t>0$, we have $s\le(1+k_t)/(1-k_t)$. Evaluate this bound at the right endpoint of each chart.
\item If $k_t^{1/3}<.266$, then $\alpha<.03765$. For $m\le.35$, $s<.375$, so the centered curvature estimate
applies, also when $m$ is negative. Its three normalized energies lie
in $[.95,1.57]$, below the lower bound $2.85$ on the constrained space. For $.35\le m\le1$ use the middle-slope curvature estimate of check~28 with $\alpha<.03765$.
\item For $m\ge1$ we have $0<m\alpha<b<.10$. The eleven finite-slope boxes cover $1\le m\le.328^{-3}$. The remaining estimate uses $\kappa=(2\pi^2 m^2)^{-1/3}\le.04$. There is overlap since $.371(.328)^2<.04$. For the first four boxes the upper bound is $Q_3<1.40$.
For boxes five through eleven and the tail we have $\kappa<.20$.
The sharper bound $Q_3<1.10+\kappa$ fits their respective energy
windows, in particular $0<Q_i\le1.15$ in the tail.
\end{itemize}

The changes from $(h,b)$ to $(\log\alpha,\log m)$ or
$(\log k_t,s^2)$ preserve orientation in the respective charts since $\det D_{h,b}(\alpha,m)=1/h$ and $s$ increases with $m$ at fixed $\alpha$. The centered cap uses $(\log\alpha,s^2)$ with the same sign. The change in \eqref{eq:coordinates} reverses this sign, giving
$J>0$ throughout the outer region.

\subsection{The spectral window at a pointed end}\label{sec:joins}
For checks 29 and 30 two estimates justify the use of the scalar
response in \eqref{eq:samples}. The first gives coercivity before
we match traces. The second places the last sample inside the window
where we know the sign of the curvature.
The third-level estimate used in both checks is in the appendix
to the finite-slope proof for check~29.

Let $m\ge1$, $0<m\alpha\le.10$, $\kappa=(2\pi^2m^2)^{-1/3}$ and
$D=2.15+3\kappa-2.8\kappa^2$. In the scaled pointed problem the form
at $Q=D$ is positive on each side separately, on the right with
zero first sine trace at the seam and on the left with only higher
modes. No common trace is needed for these two conclusions.
On the left $1+2\kappa D<3.14<4$. On the right the projection
estimate in the pointed energy-window proof charges the moving-sine
derivative loss to the higher-mode transverse reserve on the right
itself. The first component has zero initial trace. Its lower comparison
with the shifted half-line linear potential on the right uses no left
field. More precisely, the right comparison operator has the form
$-L_0\,d^2/d\xi^2+s_0\xi+P_0$ with Dirichlet data at zero.
Here $L_0$ is the retained longitudinal energy fraction and
$s_0,P_0$ are the slope and intercept of the supporting line
in the energy-window proof (check~29, \emph{The Dirichlet margin}).
The first Airy zero gives the strict bound
$P_0+2.337(L_0s_0^2)^{1/3}>D$.
At fixed parameters these positive forms are coercive by ellipticity
and the spectral gap. By affine dependence the same separate bounds
dominate $(D-Q)$ times the respective mass for $Q<D$. We can now match traces and minimize over the closed channels.

For $\kappa\le.20$ set $q=1.10+\kappa$. The moving-sine test in the appendix to the finite-slope proof (check~29)
gives the following sum of two energy terms.
\[
 \frac{1+3.54\kappa^2}{2-\kappa}
 +\frac{1-2q+q\kappa}{4-\kappa^2}
 =\frac{.8+.1\kappa+8.08\kappa^2+3.54\kappa^3}{4-\kappa^2}
 \le\frac{3661}{12375}<.296 .
\]
The inequality follows by evaluation at $.20$.
This supplies the required upper bound $.400$ for the comparison with
the sector. The first term alone would exceed $.400$.

\subsection{Verification and conclusion}\label{sec:guide}
The numbers follow the order in \href{https://github.com/michaeliu4/triangle-dirichlet-eigenvalues/blob/e6bc8455f58386bd0c0971dc804a2531bb70529f/checks.json}{\texttt{checks.json}}.
The signs are those of the log-ratio determinant in the indicated
coordinates, on scalene triangles. Each estimate holds throughout
a parameter region.
\begin{center}
\small
\begin{tabular}{@{}lll l@{}}
\toprule
Checks & Region & Spectral control & Sign and coordinates\\
\midrule
1--2 & Equilateral disk & Ground and doublet graphs & $+\,(\rho,\vartheta)$\\
3, 5--10 & Tall side & Paired levels, fourth-level bound & $+\,(r,w)$\\
4, 11--19 & Broad side & Complement and fourth-level bounds & $-\,(r,w)$\\
20--23 & Comparable arms & Joined modes and residuals & $-\,(h,b)$\\
24--26 & Fixed apex & Isolated trial levels & $-\,(\log k_t,s^2)$\\
27 & Centered cap & Constrained form and curvature & $-\,(\log\alpha,s^2)$\\
28--30 & Sloping cuts & Constrained form and curvature & $-\,(\log\alpha,\log m)$\\
\bottomrule
\end{tabular}
\end{center}
\smallskip
\noindent The \href{https://github.com/michaeliu4/triangle-dirichlet-eigenvalues/tree/e6bc8455f58386bd0c0971dc804a2531bb70529f/verification}{programs} use exact or interval arithmetic to check
inequalities for floating-point trials. We supply the integer coefficients
for two thin-arm calculations and one broad-sector calculation and check
the full angular table. The \href{https://github.com/michaeliu4/triangle-dirichlet-eigenvalues/tree/e6bc8455f58386bd0c0971dc804a2531bb70529f/analytic}{regional proofs} explain how these checks
control the full operators.

The \TeX{} files compile separately. Download version 1.0.0 from
\href{https://github.com/michaeliu4/triangle-dirichlet-eigenvalues/tree/e6bc8455f58386bd0c0971dc804a2531bb70529f}{\nolinkurl{github.com/michaeliu4/triangle-dirichlet-eigenvalues}}
or use \texttt{anc/} in the full archive. Install the dependencies in
the \href{https://github.com/michaeliu4/triangle-dirichlet-eigenvalues/blob/e6bc8455f58386bd0c0971dc804a2531bb70529f/README.md}{\texttt{README}}. From the supplement root run
\texttt{python3 run.py -{}-validate} to check files and trial data,
then \texttt{python3 run.py -{}-all} for all thirty checks and scalar tests.
Logs go to \texttt{generated-output/}. Use \texttt{-{}-check NAME} for one
entry or \texttt{-{}-scalar} for scalar tests with the supplied tables.
The scripts for Sections~\ref{sec:tall}--\ref{sec:geometry} in
\href{https://github.com/michaeliu4/triangle-dirichlet-eigenvalues/tree/e6bc8455f58386bd0c0971dc804a2531bb70529f/scalar}{\texttt{scalar/}} are \texttt{simpler\_tall.py},
\texttt{tangent.py} and \texttt{opening\_tall.py}, respectively.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
The regional bounds prove Proposition~\ref{prop:orientation}.
By affine pullback the simple levels depend analytically on shape.
Taking logarithms preserves orientation, so the ratio map is an
orientation-preserving local homeomorphism in the interior. The boundary
orders in Section~\ref{sec:geometry} let us apply Lemma~\ref{lem:arcs}.
The ratios determine shape and $\lambda_1$ determines scale.

Sections~\ref{sec:tall} and~\ref{sec:airy} cover all other triples.
Proposition~\ref{prop:local-collisions} in Appendix~\ref{app:local}
gives the stated local form of nonuniqueness.
\end{proof}

\section*{Concluding remarks}
Fix $i<j<k$ and prescribe $\lambda_j/\lambda_i$ and
$\lambda_k/\lambda_i$. How many similarity classes realize these
ratios? The pairs in Appendix~\ref{app:local} can coalesce as the
ratios vary. Can a \emph{fixed} pair of ratios have infinitely many
realizations? More sharply, does an absolute bound of the form $Ck$
hold for their number?

Can one prove geometrically that $\lambda_3$ is simple on every
scalene triangle and that the three pressure centers in
Section~\ref{sec:local} are never collinear? Given the simplicity of
$\lambda_2$ \cite{EL1,EL2}, a sign check at a single shape would then
fix the orientation throughout the interior.

\appendix
\section{Local nonuniqueness at scalene triangles}\label{app:local}

\begin{proposition}\label{prop:local-collisions}
For every triple $1\le i<j<k$ other than $(1,2,3)$, there is a real analytic family of scalene triangles $T(t)$, $|t|<\epsilon_0$, whose similarity classes form an embedded curve with nonzero derivative at $0$, such that the first $k$ eigenvalues are simple and
\[
 \lambda_i(T(t))=1,\qquad
 \lambda_j(T(t))=\text{constant},\qquad
 \lambda_k(T(t))=\lambda_k(T(-t)).
\]
In the consecutive case $k=j+1$, the constant $\lambda_j(T(t))$ may be prescribed arbitrarily close to one from above.
\end{proposition}

\begin{proof}
On a regular analytic arc of fixed $\lambda_j/\lambda_i$, suppose
$f=\lambda_k/\lambda_i$ is analytic and takes the same value twice.
If $f$ is nonconstant, at an intervening extremum it has the form
$c+(s-s_0)^{2p}g(s)$ with $p\ge1$ and $g(s_0)\ne0$.
Then $t=(s-s_0)|g(s)|^{1/(2p)}$ makes $f$ even. For constant $f$
any regular local parameter works. Rescaling to $\lambda_i=1$
preserves regularity in shape space.

\smallskip\noindent\emph{Nonconsecutive upper indices.}
On $(\alpha,\beta)$ the first $k$ levels are simple by
Lemma~\ref{lem:tall-estimates}. At each endpoint only the even--odd
doublet containing $\lambda_k$ requires attention. Project its two
modes onto the nearby spectral subspace and orthonormalize to obtain
an analytic frame. At zero tilt the modes retain opposite parities
for all nearby $\nu$. Thus the off-diagonal entry vanishes there,
and its tilt derivative at contact is $c\ne0$ by Section~\ref{sec:tall}.
Dividing that entry by the tilt gives an analytic function bounded
away from zero near contact. Hence the doublet splits for every
sufficiently small positive tilt. Compactness away from the contacts
gives simplicity throughout the slightly extended strip of Section~\ref{sec:tall}.

For the common value $z$ found there, the arc
$t\mapsto(N(z,t),t)$, $\tau\le t\le2\tau$, lies in this strip.
It is regular and analytic since $\mathcal R_\nu<0$ and the tilt
is a shape coordinate. The upper ratio agrees at its endpoints.

\smallskip\noindent\emph{Consecutive upper indices.}
Take the compact $b$-interval in Section~\ref{sec:airy} on which the limiting gap ratio has an interior value strictly below both endpoint values. Set $q=h^2$ and $L_n=q\lambda_n$. Each sum $\sum_{n\le l}L_n$ is concave in $q$. After pullback to the height-one triangle, the form is
\[
 q\|u_x\|^2+\|u_y\|^2,
\]
and the variational principle for sums expresses the sum of its first $l$ eigenvalues as an infimum of affine functions of $q$. By \eqref{eq:thin}, uniformly on the chosen interval,
\[
 L_n=\pi^2+Cq^{1/3}(\mu_n(b)+o(1)),\qquad C=(2\pi^2)^{2/3}.
\]
Apply this through $k+1$. The limiting gaps have positive minima
on the interval, so the first $k$ levels are simple for all sufficiently
small $q>0$, uniformly in $b$.

For each concave sum $A_l(q)=\sum_{n\le l}L_n(q)$, $l\le k$, we have
\[
 \frac{A_l((1+\eta)q)-A_l(q)}{\eta q}
 \le A_l'(q)\le
 \frac{A_l(q)-A_l((1-\eta)q)}{\eta q},\qquad 0<\eta<1.
\]
Multiply by $q^{2/3}$, first let $q\downarrow0$, then let $\eta\downarrow0$. The bounds converge uniformly in $b$. Subtracting consecutive sums gives
\[
 q^{2/3}\partial_q L_n=\tfrac13 C\mu_n(b)+o(1),\qquad n\le k.
\]
Consequently,
\[
 q^{2/3}\partial_q(L_j/L_i)=\frac{C}{3\pi^2}(\mu_j-\mu_i)+o(1)>0
\]
uniformly. The required height bound may depend on the triple. For $q>0$, the simple eigenvalues depend analytically on $(b,q)$ by affine pullback to a fixed triangle. Fix $q_0$ in the range of this strict inequality and let $r_0$ be
the minimum of $(L_j/L_i)(b,q_0)$ over the interval. Then $r_0>1$.
Since $L_j/L_i\to1$ uniformly as $q\downarrow0$, each $1<r<r_0$
determines a unique $q=q(b,r)\in(0,q_0)$ with $L_j/L_i=r$.
This function is analytic and tends uniformly to zero as $r\downarrow1$.

Along this curve,
\[
 \frac{L_k-L_i}{L_j-L_i}\longrightarrow
 \frac{\mu_k-\mu_i}{\mu_j-\mu_i}
\]
uniformly. Since $L_j/L_i=r>1$ is fixed, the strict interior dip
persists for $L_k/L_i$. Apply the opening observation with parameter $b$.
\end{proof}

\section*{AI statement}
GPT-6.3 Astra, Gemini 4 Neon and Claude Opus 5.5 assisted with this work.
Their contributions included proof development, computational checks,
exposition and mathematical review.
The author takes full responsibility for all mathematical results and
the contents of this manuscript.

\end{document}